\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\usepackage{graphicx}
\colorlet{linkblue}{Blue}
\newcommand{\R}{\mathbb R}

\newcommand{\ip}[2]{\langle#1,#2\rangle_p}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator*{\argmin}{argmin}
\DeclareMathOperator*{\argmax}{argmax}
\hypersetup{pdftitle={Bass calibration with finite targets: exact entropy gaps and additive reference noise}}
\title{Bass calibration with finite targets: exact entropy gaps and additive reference noise}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
For every finite terminal law and every globally integrable reference
source, the entropy-regularized Bass dual gap equals the temperature
times the reverse relative entropy of the complete optimal martingale
allocation against the current Gibbs allocation. Thus every $L^2$-start
flow and every exact proximal iteration with divergent cumulative step
time calibrates the complete conditional law, including when no latent
minimizer exists.
For finite endpoint laws and finite state-dependent reference kernels,
convex order is exactly the condition for the Bass functional to attain
its minimum. A global error bound, uniform over all reference locations
with fixed masses, gives finite-time convergence of its subgradient flow
and finite termination of its proximal iteration. The centered minimizer
of least norm is a continuous globally Lipschitz piecewise linear function
of all reference locations. At positive entropy temperature, we identify
the exact optimized Hessian through the Green operator of a reversible
conditional chain and prove the sharp smoothness constant
$D^2/(4\varepsilon)$ for targets of diameter $D$. For finite targets and
arbitrary integrable lifted sources, entropy selects the complete optimal
conditional law in reverse relative entropy and total variation. The latent approximation has sharp
order $\varepsilon$. Simultaneously vanishing reference amplitude and
temperature have a ratio-dependent limit: all latent calibrations can
collapse to zero while the endpoint martingale laws remain different.
A single fixed atomic reference has covariance-optimal experiments with
no greatest or least Blackwell experiment, with an explicit complete order.
Entropy is exactly an additive perturbation of the Bass reference for
every simplex target. Affine independence is necessary and sufficient
for this universal representation of the full conditional choice kernel.
At the boundary of convex order, one scalar
tail formula gives exact hitting criteria, Gaussian and power-law escape
rates, and the corresponding conditional terminal errors. The binary
specialization is an exact logistic convolution, which identifies the
regularized flow and its change of long-time asymptotics.
\end{abstract}
\maketitle

\section{Introduction}
Bass calibration chooses a latent variable whose noisy transport has a
prescribed terminal law and the correct conditional mean at the initial
state. A finite reference makes the calibration functional polyhedral.
This structure determines the complete dependence on the reference
locations, supplies a global error bound, and permits exact calibration
in finite time.

For probability laws with finite first moments, $\mu\preceq_{\rm cx}\nu$
means that $\int f\,d\mu\le\int f\,d\nu$ for every convex function for
which the comparison is defined. In the finite setting, this is
equivalent to the existence of a martingale matrix
\cite{Strassen1965}. Given a joint source $(X,\Xi)$ and a latent variable
$Z=z(X)$, the lifted Bass functional is
\[
 V(Z)=\sup_{\substack{(X,\Xi)\ \text{has its fixed law}\\Y\sim\nu}}
       \mathbb E[(Z+\Xi)\cdot Y]-\mathbb E[Z\cdot X].
\]
Its subgradients are conditional-mean residuals
$\mathbb E[Y\mid X]-X$ of covariance-optimal allocations, with convex
combinations when the optimizer is nonunique. The finite source labels
introduced in Section~\ref{sec:atomic-model} retain this complete joint
law, including coincident reference atoms.

For arbitrary initial laws in convex order with a finite terminal law,
Theorem~\ref{EN-thm:global-output} gives the exact certificate
\[
 \varepsilon D(\Gamma_*\Vert\Gamma_Z)
     =V_{\Xi,\varepsilon}(Z)-\inf V_{\Xi,\varepsilon},
\]
where $\Gamma_Z$ is the Gibbs allocation at the latent variable $Z$
and $\Gamma_*$ is the unique entropy-optimal martingale allocation.
This identity retains the complete source $(X,\Xi)$ and turns
variational convergence into convergence of every conditional output
law. It requires only a finite global first moment of the reference,
and permits an unattained dual infimum.

The Bass variational formulation and its gradient flow were developed
in \cite{Bass,BPS}. General-reference duality and the common-potential
representation, together with quantitative flow results, appear in
Sections~17--18 of the September manuscript \cite{Ercan}. Reference
measures beyond the Gaussian are studied in \cite{Tschiderer2024}, and
state-dependent reference kernels in \cite{Marini2026}. The present
paper develops the finite-source calibration geometry and the
interactions between entropy, vanishing reference amplitude, terminal
selection, and boundary attainment.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}p{.23\textwidth}Xp{.19\textwidth}@{}}
\toprule
\textbf{Question} & \textbf{Conclusion} & \textbf{Statement}\\
\midrule
Finite calibration &
Every finite convex-order pair attains a calibration; one polyhedral
potential represents all optimal arrays. &
\readinglink{thm:atomic-calibration}{Theorem~\ref*{thm:atomic-calibration}}\\
Exact termination &
A reference-uniform error bound gives a finite hitting time and a
finite cumulative proximal step time. &
\readinglink{thm:atomic-termination}{Theorem~\ref*{thm:atomic-termination}}\\
Varying the reference &
The least-norm calibration is globally Lipschitz and piecewise linear
on a computable finite conical subdivision. &
\readinglink{thm:atomic-selector}{Theorem~\ref*{thm:atomic-selector}}\\
Entropy curvature &
An exact reversible-chain Green correction, sharp $D^2/(4\varepsilon)$
smoothness, and positive curvature on bounded sets. &
\readinglink{EN-thm:green}{Theorems~\ref*{EN-thm:green}--\ref*{EN-thm:curvature}}\\
Continuous targets &
A smooth target multiplier, exact Green response, and entropy
contraction at every finite matrix size. &
\readinglink{EN-thm:continuousgreen}{Theorem~\ref*{EN-thm:continuousgreen}};
\readinglink{EN-cor:matrixentropy}{Corollary~\ref*{EN-cor:matrixentropy}}\\
Complete allocations &
Exact relative-entropy gap and output calibration for every finite
target, including unattained duals; complete zero-temperature selection. &
\readinglink{EN-thm:global-output}{Theorem~\ref*{EN-thm:global-output}};
\readinglink{EN-thm:selection}{Theorem~\ref*{EN-thm:selection}}\\
Two singular limits &
The ratio of temperature to reference amplitude determines the plan;
endpoint laws can differ by total variation $1/4$. &
\readinglink{thm:atomic-two-limits}{Theorem~\ref*{thm:atomic-two-limits}};
\readinglink{cor:atomic-noncommuting}{Corollary~\ref*{cor:atomic-noncommuting}}\\
Additive reference noise &
Entropy is reference convolution for every simplex target; affine
independence is the exact universal choice-kernel criterion. &
\readinglink{thm:atomic-simplex-noise}{Theorem~\ref*{thm:atomic-simplex-noise}}\\
Information and boundary &
The complete order of a fixed optimal family has no greatest or least
experiment; reference tails give exact hitting and conditional errors. &
\readinglink{thm:atomic-Blackwell-order}{Theorem~\ref*{thm:atomic-Blackwell-order}};
\readinglink{thm:atomic-tail}{Theorem~\ref*{thm:atomic-tail}}\\
\bottomrule
\end{tabularx}
\caption{Main results and their proof locations. Every link leads to the
complete statement and proof.}
\label{tab:atomic-results}
\end{table}

The optimization ingredients have established antecedents.
Hoffman's error bound \cite{Hoffman1952} and weak sharp minima
\cite{BurkeFerris1993} provide the finite-termination mechanism.
Continuous piecewise affine solution maps of parametric quadratic
programmes are classical \cite{BemporadEtAl2002}. Entropic selection of
linear-programming optimizers is treated in
\cite{CominettiSanMartin1994,Weed2018}. For martingale transport,
De March \cite[Sections~3.3 and~5.4]{DeMarch2018} gives Gibbs duality,
Schur-complement differentiation, convergence results, and the
obstruction to finite dual attainment caused by forced zero entries.
Our proofs specialize these tools to a common Bass source and retain
the actual latent variables, reference labels, target multipliers,
and complete conditional laws. This permits the uniform parameter
bounds, sharp constants and exact examples stated below.
The Gumbel expected-maximum and choice identities used in
Section~\ref{sec:atomic-noise} are classical
\cite{HazanJaakkola2012,MaddisonEtAl2014}. We identify precisely when
one additive vector in the original source space realizes all those
choices, and retain that representation through the Bass functional
and its complete allocation.

The finite-dimensional theorems concern exact variational flows and
exact proximal subproblems. Their iteration bounds are separate from
the numerical cost of solving a transport or proximal subproblem.
All total-variation distances below use half the $L^1$ distance.
The Wasserstein distance $W_2$ is the infimum of the root mean squared
distance over couplings; conditional comparisons keep the initial
source variable coupled identically.

\section{Finite sources and exact calibration}
\label{sec:atomic-model}

Let
\[
 \mu=\sum_{i=1}^N p_i\delta_{x_i},\qquad
 \nu=\sum_{j=1}^M r_j\delta_{y_j},
 \qquad p_i,r_j>0,\quad \sum_i p_i=\sum_jr_j=1.
\]
The points in each of the lists $(x_i)$ and $(y_j)$ are distinct. A finite collection of source labels $s=1,\ldots,L$ has parent labels $i(s)\in\{1,\ldots,N\}$ and masses $w_s>0$ satisfying
\[
 \sum_{s:i(s)=i}w_s=p_i.
\]
The reference kernel at $x_i$ is
\[
 q_i^\xi=\frac1{p_i}\sum_{s:i(s)=i}w_s\delta_{\xi_s},
 \qquad \xi=(\xi_s)_{s=1}^L\in(\R^d)^L.
\]
Repeated reference locations retain their source labels. This convention permits a whole parameter family, including collisions of reference atoms. The independent-reference case is obtained by choosing labels $(i,k)$, masses $w_{ik}=p_i a_k$ and locations $\xi_{ik}=\xi_k$.

Write $H=(\R^d)^N$, with
\[
 \ip zh=\sum_i p_i z_i\cdot h_i,\qquad
 H_0=\left\{z:\sum_i p_i z_i=0\right\}.
\]
The transport polytope and its martingale section are
\begin{align}
 \mathcal T&=\left\{\Gamma\in\R_+^{L\times M}:
       \sum_j\Gamma_{sj}=w_s,
       \ \sum_s\Gamma_{sj}=r_j\right\},\label{eq:atomic-T}\\
 \mathcal P&=\left\{\Gamma\in\mathcal T:
       \sum_{s:i(s)=i}\sum_j\Gamma_{sj}y_j=p_ix_i
       \quad(1\le i\le N)\right\}.\label{eq:atomic-P}
\end{align}
Define
\begin{align}
 V_\xi(z)&=\max_{\Gamma\in\mathcal T}
 \left\{\sum_{s,j}\Gamma_{sj}(z_{i(s)}+\xi_s)\cdot y_j
       -\sum_i p_i z_i\cdot x_i\right\},\label{eq:atomic-functional}\\
 P(\xi)&=\max_{\Gamma\in\mathcal P}
       \sum_{s,j}\Gamma_{sj}\xi_s\cdot y_j,\label{eq:atomic-primal}
\end{align}
where the second expression is defined when $\mathcal P\ne\varnothing$. Equation~\eqref{eq:atomic-functional} is precisely the lifted Bass functional for the fixed joint law of $(X,\Xi)$ with $\mathbb P(X=x_{i(s)},\Xi=\xi_s)=w_s$.

\begin{theorem}[Exact finite calibration]\label{thm:atomic-calibration}
For any finite reference kernels, the following conditions are equivalent:
\begin{enumerate}
 \item $\mu\preceq_{\rm cx}\nu$;
 \item $\mathcal P\ne\varnothing$;
 \item $V_\xi$ is bounded below;
 \item $V_\xi$ attains its minimum.
\end{enumerate}
When these conditions hold, $V_\xi$ is invariant under simultaneous translations of the latent vectors, its minimum equals $P(\xi)$, and its centered minimizer set
\[
 S(\xi)=\argmin_{z\in H_0}V_\xi(z)
\]
is a nonempty closed convex polyhedron.

Every centered latent minimizer $z$ admits a finite polyhedral convex function
\[
 v(a)=\max_{1\le j\le M}\{a\cdot y_j-\beta_j\}
\]
such that every maximizer $\Gamma$ of~\eqref{eq:atomic-primal} satisfies
\[
 \Gamma_{sj}>0\quad\Longrightarrow\quad
 y_j\in\partial v(z_{i(s)}+\xi_s).
\]
The same $z$ and $v$ work for every maximizing martingale array. No irreducibility, density, full affine span or strict-interior assumption is required.
\end{theorem}

\begin{proof}
By the finite form of Strassen's theorem \cite{Strassen1965}, convex order is equivalent to the existence of a martingale matrix $\pi_{ij}$ with row sums $p_i$ and column sums $r_j$. Given such a matrix, the array
\[
 \Gamma_{sj}=\frac{w_s}{p_{i(s)}}\pi_{i(s),j}
\]
belongs to $\mathcal P$. Conversely, summing an array in $\mathcal P$ over its source labels gives a martingale matrix. This proves the equivalence of the first two conditions.

For $\Gamma\in\mathcal P$, the expression inside the maximum in~\eqref{eq:atomic-functional} equals $\sum_{s,j}\Gamma_{sj}\xi_s\cdot y_j$. Hence $V_\xi\ge P(\xi)$ whenever $\mathcal P$ is nonempty. The finite linear programme~\eqref{eq:atomic-primal} has a compact feasible set. Its dual is
\begin{equation}\label{eq:atomic-dual}
 \min_{z,\beta}\left\{
 \sum_s w_s\max_j\bigl((z_{i(s)}+\xi_s)\cdot y_j-\beta_j\bigr)
 +\sum_jr_j\beta_j-\sum_i p_i z_i\cdot x_i\right\}.
\end{equation}
Indeed, introduce one multiplier for each source mass, target mass and martingale equation; minimizing over the source-mass multipliers produces the displayed maxima. Finite linear programming duality gives equality of the primal and dual values and attainment of the dual. For each fixed $z$, ordinary transport duality identifies the infimum over $\beta$ in~\eqref{eq:atomic-dual} with $V_\xi(z)$. Therefore $\min V_\xi=P(\xi)$, with attainment.

For the converse, let $\mathcal V=\operatorname{vert}(\mathcal T)$. For $\gamma\in\mathcal V$, put
\begin{equation}\label{eq:atomic-normal}
 a_{\gamma,i}=\frac1{p_i}\sum_{s:i(s)=i,j}\gamma_{sj}y_j-x_i,
 \qquad c_\gamma(\xi)=\sum_{s,j}\gamma_{sj}\xi_s\cdot y_j.
\end{equation}
Then
\begin{equation}\label{eq:atomic-max-affine}
 V_\xi(z)=\max_{\gamma\in\mathcal V}\{\ip{a_\gamma}z+c_\gamma(\xi)\}.
\end{equation}
A finite maximum of affine functions that is bounded below attains its infimum: its epigraph is a nonempty polyhedron, and the corresponding finite linear programme has a finite attained optimum. At a minimizer, the zero vector belongs to the convex hull of the active $a_\gamma$. The same convex combination of the corresponding vertices $\gamma$ belongs to $\mathcal P$. Thus boundedness below implies the second condition.

Convex order implies equality of the barycenters, so the average of every $a_\gamma$ is zero. This gives translation invariance and allows any minimizer to be centered. Formula~\eqref{eq:atomic-max-affine} gives
\begin{equation}\label{eq:atomic-S}
 S(\xi)=\{z\in H_0:\ip{a_\gamma}z\le P(\xi)-c_\gamma(\xi)
                           \text{ for every }\gamma\in\mathcal V\}.
\end{equation}

Choose any centered latent minimizer $z$. The finite transport dual attains its minimum over $\beta$ for this fixed $z$, so $(z,\beta)$ is optimal in~\eqref{eq:atomic-dual}. For every primal optimum, the primal--dual gap is the sum of nonnegative complementary-slackness terms. Hence each positive $\Gamma_{sj}$ satisfies
\[
 v(z_{i(s)}+\xi_s)
 =(z_{i(s)}+\xi_s)\cdot y_j-\beta_j.
\]
The slope $y_j$ is therefore a subgradient of $v$ at the indicated point. This applies to every primal optimum with the same chosen dual pair.
\end{proof}

\begin{remark}
For an atomic reference, the subgradient representation permits conditional randomization when several source slots reach the same point of the latent-plus-reference space. A deterministic gradient representation requires a separate differentiability condition and is not asserted here. In particular, the theorem includes the case $\mu=\nu$ and deterministic references.
\end{remark}

\section{A computable uniform error bound}

The following quantitative form of Hoffman's error bound is included to keep the constants and the uniformity in $\xi$ explicit. The underlying error-bound principle is classical \cite{Hoffman1952}; the corresponding optimization terminology is a weak sharp minimum \cite{BurkeFerris1993}.

\begin{lemma}[Fixed normals]\label{lem:atomic-Hoffman}
Let $a_1,\ldots,a_K$ be vectors in a finite-dimensional real Hilbert space. Suppose
\[
 C_b=\{z:\langle a_k,z\rangle\le b_k\quad(1\le k\le K)\}
\]
is nonempty. For every nonempty linearly independent subset $I$ of the nonzero vectors, let
\[
 G_I=(\langle a_i,a_j\rangle)_{i,j\in I},\qquad
 H_A=\max_I\sqrt{\frac{|I|}{\lambda_{\min}(G_I)}}.
\]
Then
\begin{equation}\label{eq:atomic-Hoffman}
 \dist(z,C_b)\le H_A\max_k(\langle a_k,z\rangle-b_k)_+.
\end{equation}
The same $H_A$ works for every feasible right-hand side $b$. If all the normals vanish, $C_b$ is the whole space and its distance is identically zero.
\end{lemma}

\begin{proof}
Let $s$ be the metric projection of $z$ onto $C_b$. The projection optimality condition represents $z-s$ as a nonnegative combination of normals active at $s$. A representation with the fewest nonzero coefficients has linearly independent normals: a linear relation would permit one coefficient to be reduced to zero while retaining nonnegativity. Write
\[
 z-s=\sum_{i\in I}\lambda_i a_i,\qquad \lambda_i\ge0,
 \qquad\langle a_i,s\rangle=b_i.
\]
Let $e=\max_k(\langle a_k,z\rangle-b_k)_+$. Then
\[
 \|z-s\|^2
 =\sum_{i\in I}\lambda_i(\langle a_i,z\rangle-b_i)
 \le e\|\lambda\|_1
 \le e\sqrt{|I|}\|\lambda\|_2.
\]
Moreover,
\[
 \|z-s\|^2=\lambda^{\mathsf T}G_I\lambda
 \ge\lambda_{\min}(G_I)\|\lambda\|_2^2.
\]
Combining the two inequalities and cancelling $\|z-s\|$ proves the claim. The case $z=s$ is immediate.
\end{proof}

\begin{theorem}[Uniform weak sharpness and finite termination]\label{thm:atomic-termination}
Assume $\mu\preceq_{\rm cx}\nu$. There exists $\alpha>0$, depending only on the endpoint atoms and masses, the source masses $w_s$ and the parent labels $i(s)$, such that for every reference-location vector $\xi$ and every $z\in H_0$,
\begin{equation}\label{eq:atomic-sharp}
 V_\xi(z)-P(\xi)\ge\alpha\dist_p(z,S(\xi)).
\end{equation}
One may take $\alpha=H_A^{-1}$ from Lemma~\ref{lem:atomic-Hoffman} using the normals~\eqref{eq:atomic-normal} in the weighted Hilbert structure. If all the normals vanish, every point is a minimizer and any positive $\alpha$ is admissible.

The subgradient flow
\[
 \dot z_t\in-\partial V_\xi(z_t)
\]
reaches an exact calibration by time
\begin{equation}\label{eq:atomic-hitting-time}
 T\le\frac{\dist_p(z_0,S(\xi))}{\alpha}.
\end{equation}
The proximal iteration with arbitrary positive steps,
\[
 z_{n+1}=\argmin_z\left\{V_\xi(z)+\frac{\|z-z_n\|_p^2}{2h_n}\right\},
 \qquad h_n>0,
\]
has reached $S(\xi)$ at every index $n$ for which
\begin{equation}\label{eq:atomic-prox-time}
 \sum_{k=0}^{n-1}h_k\ge\frac{\dist_p(z_0,S(\xi))}{\alpha}.
\end{equation}
In particular, a divergent cumulative step time gives finite termination. After either evolution reaches the minimizer set, it remains stationary.
\end{theorem}

\begin{proof}
In~\eqref{eq:atomic-S}, the left-hand normals do not depend on $\xi$. The largest violated inequality equals $V_\xi(z)-P(\xi)$, which is nonnegative. Lemma~\ref{lem:atomic-Hoffman} proves~\eqref{eq:atomic-sharp} uniformly in the reference locations.

Write $d(t)=\dist_p(z_t,S(\xi))$. The squared distance to a closed convex set is continuously differentiable, with gradient twice the displacement from its metric projection. At almost every time at which $d(t)>0$, the subgradient inequality gives
\[
 \frac12\frac{d}{dt}d(t)^2
 =-\ip{g_t}{z_t-P_{S(\xi)}z_t}
 \le-[V_\xi(z_t)-P(\xi)]\le-\alpha d(t).
\]
Thus $d'(t)\le-\alpha$ until the distance vanishes. The finite convex function is globally Lipschitz and its maximal-monotone subgradient generates a unique flow. At a minimizer the stationary solution is a flow, so uniqueness proves stationarity after the hitting time.

For the proximal claim, put $g_{n+1}=(z_n-z_{n+1})/h_n\in\partial V_\xi(z_{n+1})$. If $z_{n+1}\notin S(\xi)$, weak sharpness and the subgradient inequality imply $\|g_{n+1}\|_p\ge\alpha$. Let $s_n=P_{S(\xi)}z_n$ and $d_n=\dist_p(z_n,S(\xi))$. Then
\begin{align*}
 d_n^2
 &=\|z_{n+1}-s_n\|_p^2
   +2h_n\ip{g_{n+1}}{z_{n+1}-s_n}
   +h_n^2\|g_{n+1}\|_p^2\\
 &\ge d_{n+1}^2+2h_n\alpha d_{n+1}+h_n^2\alpha^2
 =(d_{n+1}+\alpha h_n)^2.
\end{align*}
Consequently $d_n\ge d_{n+1}+\alpha h_n$ whenever the next iterate lies outside the minimizer set. Summing gives~\eqref{eq:atomic-prox-time}. A proximal step started at a minimizer returns that minimizer.
\end{proof}

\begin{corollary}[A posteriori certificate]\label{cor:atomic-certificate}
Let $\Gamma\in\mathcal P$, let $z\in H_0$, and let $\beta\in\R^M$. Define
\begin{align*}
 U_\xi(z,\beta)&=\sum_s w_s\max_j\{(z_{i(s)}+\xi_s)\cdot y_j-\beta_j\}
                  +\sum_jr_j\beta_j-\sum_i p_i z_i\cdot x_i,\\
 L_\xi(\Gamma)&=\sum_{s,j}\Gamma_{sj}\xi_s\cdot y_j.
\end{align*}
Then
\[
 0\le V_\xi(z)-P(\xi)\le U_\xi(z,\beta)-L_\xi(\Gamma),
 \qquad
 \dist_p(z,S(\xi))\le\frac{U_\xi(z,\beta)-L_\xi(\Gamma)}{\alpha}.
\]
Thus a feasible primal array and a dual candidate certify both optimality error and latent error. For rational source data and rational candidates, feasibility and the primal--dual gap are checked exactly; the displayed Gram-matrix formula gives an explicit algebraic value of $\alpha$.
\end{corollary}

\section{Whole parameter families}

Continuous piecewise affine solution maps are a standard feature of strictly convex multiparametric quadratic programmes; see, for example, \cite{BemporadEtAl2002}. Here the right-hand side is itself the value of a transport programme. The following argument constructs the complete conical subdivision through both stages and includes degenerate reference locations.

\begin{theorem}[Continuous piecewise linear calibration]\label{thm:atomic-selector}
Fix the endpoints, masses and source labels as above, with $\mu\preceq_{\rm cx}\nu$. The value $P(\xi)$ is convex, positively homogeneous and piecewise linear in the reference locations. The centered minimizer of least norm,
\[
 z^\circ(\xi)=\argmin\{\tfrac12\|z\|_p^2:z\in S(\xi)\},
\]
is well defined, continuous, globally Lipschitz, positively homogeneous and piecewise linear on a finite polyhedral conical subdivision of $(\R^d)^L$.

Both the subdivision and every linear formula for $z^\circ$ are computable from the vertices of $\mathcal T$ and $\mathcal P$ by finite linear algebra. With rational fixed data, their defining inequalities and all linear formulas are rational. Along every affine path of reference locations there is a choice of optimal primal vertex with only finitely many changes.
\end{theorem}

\begin{proof}
Let $\mathcal R=\operatorname{vert}(\mathcal P)$. Then
\[
 P(\xi)=\max_{\rho\in\mathcal R}c_\rho(\xi),
 \qquad c_\rho(\xi)=\sum_{s,j}\rho_{sj}\xi_s\cdot y_j,
\]
which proves the assertion about the value. For each $\rho$, its closed value cone is
\[
 C_\rho=\{\xi:c_\rho(\xi)\ge c_{\rho'}(\xi)\text{ for every }\rho'\in\mathcal R\}.
\]
On this cone the right-hand side of the $\gamma$th inequality in~\eqref{eq:atomic-S} is the linear function
\[
 b_{\rho,\gamma}(\xi)=c_\rho(\xi)-c_\gamma(\xi).
\]

For each linearly independent subset $I\subset\mathcal V$ of the nonzero normals, define
\[
 G_I=(\ip{a_\gamma}{a_{\gamma'}})_{\gamma,\gamma'\in I},\qquad
 z_{\rho,I}(\xi)=\sum_{\gamma\in I}
       [G_I^{-1}b_{\rho,I}(\xi)]_\gamma\,a_\gamma,
 \qquad
 \lambda_{\rho,I}(\xi)=-G_I^{-1}b_{\rho,I}(\xi).
\]
Include $I=\varnothing$, with $z_{\rho,\varnothing}=0$. Let $C_{\rho,I}$ be the set of $\xi\in C_\rho$ satisfying
\[
 \lambda_{\rho,I}(\xi)\ge0,
 \qquad
 \ip{a_\gamma}{z_{\rho,I}(\xi)}\le b_{\rho,\gamma}(\xi)
 \quad\text{for every }\gamma\in\mathcal V.
\]
These are closed polyhedral cones. On $C_{\rho,I}$, the vector $z_{\rho,I}$ is feasible, the constraints indexed by $I$ are active, and
\[
 z_{\rho,I}+\sum_{\gamma\in I}\lambda_{\rho,I,\gamma}a_\gamma=0.
\]
The Karush--Kuhn--Tucker conditions therefore identify $z_{\rho,I}$ as the unique least-norm point of $S(\xi)$.

Conversely, at a least-norm point the negative displacement from the origin is a nonnegative combination of active normals. As in Lemma~\ref{lem:atomic-Hoffman}, a linearly independent subcollection suffices. Choosing an optimal value vertex $\rho$ gives one of the cones $C_{\rho,I}$. Hence finitely many such cones cover the full parameter space, and the corresponding linear maps agree on all intersections because the least-norm point is unique.

This finite closed cover proves continuity, including at degenerate parameters. Indeed, for a convergent sequence of parameters, every subsequence has a further subsequence contained in one fixed cone; its linear formula converges to that cone's formula at the limit. A segment meets each cone in an interval, so finitely many breakpoints partition it into intervals on which one linear formula applies. If $L$ is the largest operator norm of the finitely many formulas, summation along these intervals gives
\[
 \|z^\circ(\xi)-z^\circ(\eta)\|_p\le L\|\xi-\eta\|.
\]
Any fixed norm may be used on the finite-dimensional parameter space, including $\|\xi\|_w^2=\sum_sw_s|\xi_s|^2$. Conical homogeneity gives positive homogeneity. Refining the finite cone cover by its bounding hyperplanes gives a finite conical subdivision if a face-to-face subdivision is desired.

Finally, on an affine parameter path each $c_\rho$ is affine in the path parameter. The upper envelope of finitely many affine functions has only finitely many changes of maximizing affine function. A fixed ordering resolves ties, yielding a piecewise constant choice of maximizing primal vertex. This remains valid for a path contained in a tie set.
\end{proof}

\begin{remark}
The Lipschitz statement compares reference locations under the fixed source-label coupling. It does not assert a uniform Wasserstein Lipschitz bound when atom masses or source labels vary. The number of transport vertices and parameter cones can be large; the finite construction makes no polynomial-time complexity claim.
\end{remark}

\begin{corollary}[Stability under a uniformly small change of objective]\label{cor:atomic-uniform-perturbation}
Suppose a convex function $F$ satisfies
\[
 V_\xi(z)-\delta\le F(z)\le V_\xi(z)
 \qquad(z\in H_0)
\]
and $z_F$ minimizes $F$. Then
\[
 \dist_p(z_F,S(\xi))\le\delta/\alpha.
\]
More generally, if $|F-V_\xi|\le\delta$, the bound is $2\delta/\alpha$.
\end{corollary}
\begin{proof}
For $s\in S(\xi)$, one has $V_\xi(z_F)\le F(z_F)+\delta\le F(s)+\delta\le P(\xi)+\delta$. Apply~\eqref{eq:atomic-sharp}. The two-sided version uses the second error allowance at $s$.
\end{proof}

\section{An exact eight-cone example}\label{sec:atomic-eightcone}

Take
\[
 \mu=\tfrac12(\delta_{-1/4}+\delta_{1/4}),\qquad
 \nu=\tfrac14\delta_{-1}+\tfrac12\delta_0+\tfrac14\delta_1,
\]
and
\[
 q_{-1/4}=\tfrac12(\delta_{-u}+\delta_u),\qquad
 q_{1/4}=\tfrac12(\delta_{-v}+\delta_v).
\]
Every centered latent vector has the form $(-z,z)$. Set $U=|u|$, $W=|v|$ and $a=|U-W|/2$. The four latent-plus-reference slots have equal mass $1/4$ and locations
\[
 -z-u,\quad -z+u,\quad z-v,\quad z+v.
\]
The optimal transport to $\nu$ sends a minimum slot to $-1$, a maximum slot to $1$ and the remaining mass to zero, with arbitrary splitting at ties. Consequently its covariance is one quarter of the range of these four numbers. It follows that
\begin{equation}\label{eq:atomic-example}
 V_{u,v}(z)=\frac{U+W}{4}+\frac12\max\{a,|z|\}-\frac z4.
\end{equation}
In particular,
\[
 z^\circ(u,v)=\frac{\bigl||u|-|v|\bigr|}{2},\qquad
 P(u,v)=\frac{|u|+|v|}{4}+\frac{\bigl||u|-|v|\bigr|}{8}.
\]
The axes and the lines $u=v$ and $u=-v$ give eight closed parameter cones on which these formulas are linear. The weighted latent norm is $|z|$, and direct inspection of~\eqref{eq:atomic-example} gives the sharp global modulus $\alpha=1/4$. For $z_0\ge-a$, the subgradient flow reaches the unique calibration after exactly $4|z_0-a|$ units of time. For $z_0<-a$, the exact hitting time is
\[
 \frac43(-a-z_0)+8a.
\]
This example has a nontrivial martingale transport polytope; the optimal allocation changes when the dominant reference amplitude changes.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.95\textwidth]{Atomic-Bass-Fan.pdf}
 \caption{The exact parameter geometry of the four-slot example.
 Left: the reference-covariance coefficient polygon has vertices
 $(\pm3,\pm1)/8$ and $(\pm1,\pm3)/8$; its support function is $P(u,v)$.
 Right: the normal cones are the eight regions on which $2z^\circ(u,v)$
 has the displayed linear formula. The coefficients and cones are exact.}
 \label{fig:atomic-fan}
\end{figure}
\section{Entropy regularization and the reversible conditional chain}
\label{EN-sec:geometry}
For a source-slot law $w=(w_s)$ and terminal law
$\nu=\sum_jr_j\delta_{y_j}$, define
\[
 \mathcal D(\Gamma)=\sum_{s,j}\Gamma_{sj}
       \log\frac{\Gamma_{sj}}{w_sr_j},\qquad 0\log0=0.
\]
At temperature $\varepsilon>0$, the regularized lifted functional is
\begin{align}\label{EN-eq:functional}
 V_{\xi,\varepsilon}(z)
 &=\max_{\Gamma\in\mathcal T}
 \left\{\sum_{s,j}\Gamma_{sj}(z_{i(s)}+\xi_s)\cdot y_j
             -\varepsilon\mathcal D(\Gamma)\right\}
       -\sum_i p_i z_i\cdot x_i.
\end{align}
Entropy regularization of a linear programme and its zero-temperature
selection are classical \cite{CominettiSanMartin1994,Weed2018}.
Gibbs duality and differentiation of partially minimized entropic
transport objectives are also established tools; see
\cite[Sections~3.3 and~6.1]{DeMarch2018}.
We identify the curvature and response of the Bass functional after
the target masses have been enforced, and retain its martingale
constraints in the limiting statements. The second-variation identity
is retained from \cite[Section~18]{Ercan}. The conditional covariance
Laplacian, its inverse Poisson operator, and the two-step
data-augmentation interpretation already occur in
\cite[Section~26]{Ercan}; here they are applied to the optimized
Bass Hessian with its full latent response.

Write $F_{\xi,\varepsilon}$ for the maximum in
\eqref{EN-eq:functional}. Its finite-target dual is
\begin{equation}\label{EN-eq:dual}
 F_{\xi,\varepsilon}(z)
 =\min_{b\in\mathbb R^M/\mathbb R\mathbf1}
 \left\{\sum_s w_s\varepsilon\log\sum_jr_j
  e^{((z_{i(s)}+\xi_s)\cdot y_j-b_j)/\varepsilon}
                 +\sum_jr_jb_j\right\}.
\end{equation}
The minimizing $b$ is unique modulo constants. Indeed, its Hessian
is positive on the quotient, as calculated below. Existence follows by
normalizing $\min_j b_j=0$: the dual objective is at least
$\sum_j r_jb_j+\varepsilon\log(\min_jr_j)
-\sum_sw_s|a_s|\max_j|y_j|$, which is coercive in this gauge.
Put $a_s=z_{i(s)}+\xi_s$
and define the conditional probabilities and means
\[
 R_{sj}=\frac{r_j e^{(a_s\cdot y_j-b_j)/\varepsilon}}
                 {\sum_kr_ke^{(a_s\cdot y_k-b_k)/\varepsilon}},
 \qquad m_s=\sum_jR_{sj}y_j.
\]
They satisfy $\sum_sw_sR_{sj}=r_j$. All entries are positive, including
when the reference has atoms or several source slots have the same location.

\begin{theorem}[Exact Hessian and Green operator]
\label{EN-thm:green}
Let $h=(h_i)$ be a latent perturbation. Define
\[
 C=\operatorname{diag}(r)-R^{\mathsf T}\operatorname{diag}(w)R,
 \qquad
 K=\operatorname{diag}(r)^{-1}R^{\mathsf T}
          \operatorname{diag}(w)R,
\]
and
\[
 a=\sum_s w_s h_{i(s)}^{\mathsf T}\operatorname{Cov}_{R_s}(Y)h_{i(s)},
 \quad v_j=\sum_sw_sR_{sj}h_{i(s)}\cdot(y_j-m_s),
 \quad d_j=v_j/r_j.
\]
Then $K$ is the reversible Markov chain obtained by conditioning a
terminal label on its source slot and resampling a terminal label.
It is positive self-adjoint in $\ell^2(r)$, has constants as its
one-dimensional fixed space, and has centered spectral radius
$\rho<1$. The derivative of the target multiplier is the solution of
$C\dot b=v$, or equivalently
\[
 \dot b=(I-K)^{-1}d\quad\text{in the gauge }\sum_jr_j\dot b_j=0.
\]
The optimized Hessian is
\begin{equation}\label{EN-eq:green}
 \varepsilon D^2F_{\xi,\varepsilon}(z)[h,h]
 =a-\langle d,(I-K)^{-1}d\rangle_r.
\end{equation}
On the centered space $(I-K)^{-1}=\sum_{n\ge0}K^n$. If the correction
in \eqref{EN-eq:green} is truncated after $n=N$, its omitted part lies
between zero and
\begin{equation}\label{EN-eq:greentail}
 \frac{\rho^{N+1}}{1-\rho}\|d\|_r^2.
\end{equation}
Furthermore $C$ is the graph Laplacian with edge conductances
$c_{jk}=\sum_sw_sR_{sj}R_{sk}$ for $j\ne k$.
\end{theorem}
\begin{proof}
The first-order target equations in \eqref{EN-eq:dual} give the
displayed marginals. Their derivative is
$C\dot b=v$. The Hessian in $b$ is $C/\varepsilon$, whose quadratic
form is $\varepsilon^{-1}\sum_sw_s\operatorname{Var}_{R_s}(b_Y)$.
It vanishes exactly on constants. Thus the implicit function theorem
applies on the quotient and the optimized value is smooth.

Differentiating twice before eliminating $\dot b$ gives
\[
 \varepsilon F''=\sum_sw_s
  \operatorname{Var}_{R_s}(h_{i(s)}\cdot Y-\dot b_Y)
 =a-2v^{\mathsf T}\dot b+\dot b^{\mathsf T}C\dot b.
\]
Substitution of $C\dot b=v$ proves \eqref{EN-eq:green}.
Bayes' formula gives the stated conditional chain. Its detailed balance
matrix is $\operatorname{diag}(r)K=R^{\mathsf T}\operatorname{diag}(w)R$,
which is positive semidefinite. All its entries are positive, so the
only eigenvalue one is the constant eigenvalue. On the centered space
all eigenvalues belong to $[0,\rho]$ with $\rho<1$. The geometric series
and \eqref{EN-eq:greentail} now follow by spectral decomposition.
Finally $C_{jk}=-c_{jk}$ off the diagonal, and its row sums vanish.
\end{proof}

\begin{theorem}[Sharp smoothness and positive-temperature curvature]
\label{EN-thm:curvature}
Let $D=\operatorname{diam}(\operatorname{supp}\nu)$ and
$\Sigma_\nu=\operatorname{Cov}(\nu)$. Then
\begin{equation}\label{EN-eq:smooth}
 0\le D^2F_{\xi,\varepsilon}(z)[h,h]
 \le\frac{D^2}{4\varepsilon}
       \sum_i p_i|h_i-\overline h|^2,
 \qquad \overline h=\sum_ip_ih_i.
\end{equation}
The coefficient $1/4$ is sharp. If the set of source positions
$\{a_s\}$ has diameter at most $L$, then
\begin{equation}\label{EN-eq:lower}
 D^2F_{\xi,\varepsilon}(z)[h,h]
 \ge\frac{e^{-LD/\varepsilon}}{\varepsilon}
     \operatorname{tr}\bigl(\Sigma_\nu\operatorname{Cov}_p(h)\bigr).
\end{equation}
In particular, positive temperature gives strong convexity modulo
translations on bounded latent sets whenever $\nu$ has full affine span.
The reference may be entirely atomic. Both bounds are independent of
the number of target atoms and their smallest mass.

If $R_{sj}\ge\vartheta r_j$ for all $s,j$, then the Green-series
radius in Theorem~\ref{EN-thm:green} satisfies $\rho\le(1-\vartheta)^2$.
One may take $\vartheta=e^{-LD/\varepsilon}$ under the preceding
diameter assumption.
\end{theorem}
\begin{proof}
The Hessian equals
\[
 \varepsilon^{-1}\min_{\beta\in\mathbb R^M}
 \sum_sw_s\operatorname{Var}_{R_s}(h_{i(s)}\cdot Y-\beta_Y).
\]
Choosing $\beta_j=\overline h\cdot y_j$, and using the variance bound
for a scalar variable in an interval of length $D|h_i-\overline h|$,
proves \eqref{EN-eq:smooth}. For sharpness take a symmetric two-point
target, a deterministic reference, $z=0$ and a centered scalar
perturbation parallel to the two atoms. Then $\dot b=0$ and equality
holds in the upper bound.

The marginal equations imply, for every $j,k$,
\[
 \min_s a_s\cdot(y_j-y_k)\le b_j-b_k
       \le\max_s a_s\cdot(y_j-y_k).
\]
For example, if the upper inequality failed, then
$R_{sj}/r_j<R_{sk}/r_k$ at every source slot, contradicting the two
marginal equations after averaging. Consequently the scores at a
fixed slot differ by at most $LD$. Hence $R_{sj}\ge\vartheta r_j$,
where $\vartheta=e^{-LD/\varepsilon}$.

The variance of a mixture gives
$\operatorname{Var}_{R_s}(u)\ge\vartheta\operatorname{Var}_r(u)$.
Moreover,
\[
 \sum_i p_i\operatorname{Var}_r(h_i\cdot Y-\beta_Y)
 =\operatorname{tr}(\Sigma_\nu\operatorname{Cov}_p(h))
       +\operatorname{Var}_r(\overline h\cdot Y-\beta_Y).
\]
Minimizing over $\beta$ proves \eqref{EN-eq:lower}.
For $\vartheta<1$, put
$R'_s=(R_s-\vartheta r)/(1-\vartheta)$. These probability rows still
average to $r$. Their conditional chain $K'$ is therefore a reversible
Markov contraction on $\ell^2(r)$, and expansion gives
\[
 K=\vartheta(2-\vartheta)\mathbf1r^{\mathsf T}
                 +(1-\vartheta)^2K'.
\]
On centered vectors this proves $\rho\le(1-\vartheta)^2$.
For $\vartheta=1$, $K=\mathbf1r^{\mathsf T}$ and the centered radius
is zero. This is the positive-component calculation from
\cite[Section~26]{Ercan}.
\end{proof}

\begin{corollary}[Compact targets and integrable reference sources]
\label{EN-cor:compacttarget}
Let $\nu$ be compactly supported, let $X\in L^2$, and let
$\mathbb E|\Xi|<\infty$ for a fixed joint source law $(X,\Xi)$.
The smoothness bound \eqref{EN-eq:smooth}, interpreted as a global
$C^{1,1}$ bound and its quadratic Taylor inequality, holds on
$L^2(\sigma(X))$. Independence of $X$ and $\Xi$ is unnecessary.
If $Z$ and $\Xi$ have bounded supports, the strong-convexity bound
\eqref{EN-eq:lower} also holds, with $L$ the diameter of the support
of $Z+\Xi$. On a latent segment one uses a common bound for this
diameter along the segment.
\end{corollary}
\begin{proof}
For finite targets, the preceding arguments replace the sum over slots
by expectation. The finite target multiplier still exists: its
coercive lower bound only uses $\mathbb E|Z+\Xi|<\infty$.
Differentiation of the log-sum-exp and the finite quotient equations
is justified for bounded latent perturbations by the bounded target.
The upper quadratic Taylor bound then extends to all Hilbert
increments by density. Equivalently the gradient is globally
$D^2/(4\varepsilon)$-Lipschitz.

For a general compact target, partition its support into finitely many
Borel cells of diameter at most $\delta_n\downarrow0$. Let
$Y_n=\mathbb E[Y\mid\text{cell of }Y]$ and write $\nu_n=\mathcal L(Y_n)$.
Then $|Y-Y_n|\le\delta_n$, the target diameters are at most $D$, and
the covariance matrices converge to $\Sigma_\nu$. Glue a competing
plan through this fixed target coupling, in either direction.
Conditional processing cannot increase relative entropy, and the
covariance changes by at most $\delta_n\mathbb E|Z+\Xi|$. Therefore
\[
 |F_{\varepsilon,\nu}(Z)-F_{\varepsilon,\nu_n}(Z)|
       \le\delta_n\mathbb E|Z+\Xi|.
\]
This converges uniformly on Hilbert bounded sets. The uniform
quadratic Taylor bounds pass to the limit and give convex $C^{1,1}$
regularity with the same constant. One way to see the differentiability
directly is to pass the uniform second-difference bound to the limit;
for a convex function this bounds both directional derivatives by the
same affine first-order term with a quadratic remainder.
The lower convexity inequalities pass in the same way on bounded
latent segments, since $\operatorname{Cov}(\nu_n)\to\Sigma_\nu$.
\end{proof}

\subsection{Continuous targets, multiplier response and matrix entropy}
\label{EN-sec:continuousgreen}
The conditional covariance and its Poisson inverse already appear in the
September paper \cite[Theorems~26.2--26.3 and Corollary~26.6]{Ercan}.
The Bass second variation uses that inverse to eliminate the target
multiplier. The following result retains the entire compact target law,
including its continuous part, and justifies differentiation in the
space of bounded source perturbations.

Let $(\Omega,\lambda)$ be a probability space, let
$A\in L^\infty(\lambda;\mathbb R^d)$, and let $\nu$ have compact support
$S=\operatorname{supp}\nu\subset\mathbb R^d$. Define
\[
 F_\varepsilon(A)=\sup_\Gamma
 \left\{\int A(\omega)\cdot y\,\Gamma(d\omega,dy)
           -\varepsilon D(\Gamma\Vert\lambda\otimes\nu)\right\},
\]
where $\Gamma$ has marginals $\lambda$ and $\nu$. In the Bass problem,
$A=Z(X)+\Xi$ on the fixed source space and perturbations have the form
$H=H(X)$.

\begin{theorem}[Continuous target Green formula]
\label{EN-thm:continuousgreen}
For every $\varepsilon>0$ there is a continuous multiplier $b:S\to\mathbb R$,
unique modulo constants, such that the optimal allocation has density
\begin{equation}\label{EN-eq:continuousgibbs}
 r(\omega,y)=
 \frac{\exp((A(\omega)\cdot y-b(y))/\varepsilon)}
      {\int_S\exp((A(\omega)\cdot u-b(u))/\varepsilon)\,\nu(du)}.
\end{equation}
Its two marginal identities are
$\int_Sr(\omega,y)\nu(dy)=1$ and
$\mathbb E_\lambda r(\cdot,y)=1$.
If $L$ bounds the essential support diameter of $A$, and
$D=\operatorname{diam}(S)$, put
\[
 \vartheta=e^{-LD/\varepsilon},\qquad
 \beta=\vartheta(2-\vartheta),\qquad
 \rho_0=(1-\vartheta)^2.
\]
Then $\vartheta\le r\le\vartheta^{-1}$, and the reversible operator
\begin{equation}\label{EN-eq:continuouschain}
 Kf(y)=\int_S k(y,u)f(u)\,\nu(du),\qquad
 k(y,u)=\mathbb E_\lambda[r(\cdot,y)r(\cdot,u)],
\end{equation}
is positive self-adjoint, fixes constants, and has centered operator
norm at most $\rho_0$ on both $L^2(\nu)$ and $C(S)$ with the supremum norm.
Thus $(I-K)^{-1}$ exists on the centered subspaces, with norm at most
$1/\beta$.

In the gauge $\int b\,d\nu=0$, the multiplier and $F_\varepsilon$ depend
smoothly on $A$ in its $L^\infty$ norm. For a bounded perturbation $H$,
put
\[
 m(\omega)=\int_S y r(\omega,y)\nu(dy),\qquad
 a_H=\mathbb E_\lambda
 [H^\top\operatorname{Cov}_{r(\omega,\cdot)\nu}(Y)H],
\]
\[
 d_H(y)=\mathbb E_\lambda
 [r(\cdot,y)H\cdot(y-m)].
\]
Then $\int d_H\,d\nu=0$, and
\begin{equation}\label{EN-eq:continuousresponse}
 \dot b=(I-K)^{-1}d_H,\qquad
 \varepsilon D^2F_\varepsilon(A)[H,H]
    =a_H-\langle d_H,(I-K)^{-1}d_H\rangle_{L^2(\nu)}.
\end{equation}
Replacing the Green inverse in this expression by
$\sum_{n=0}^NK^n$ omits a nonnegative correction at most
\begin{equation}\label{EN-eq:continuousgreentail}
 \frac{\rho_0^{N+1}}{\beta}\|d_H\|_{L^2(\nu)}^2.
\end{equation}
All constants are independent of target atom counts and masses.
\end{theorem}

\begin{proof}
We give an existence and differentiation argument on the compact support.
Write $M=\|A\|_\infty$ and choose $y_0\in S$. For $b\in C(S)$ set
\[
 Z_b(\omega)=\int_S
       e^{(A(\omega)\cdot u-b(u))/\varepsilon}\nu(du),
 \qquad
 Tb(y)=\varepsilon\log\mathbb E_\lambda
           \frac{e^{A\cdot y/\varepsilon}}{Z_b}.
\]
The map $b\mapsto Tb-Tb(y_0)$ is continuous in the supremum norm and
maps the compact convex set
$\{b\in C(S):b(y_0)=0,\ \operatorname{Lip}(b)\le M\}$ into itself.
The Lipschitz bound follows by comparing the integrands at two terminal
points; compactness is Arzel\`a--Ascoli. Schauder's fixed point theorem
therefore gives $Tb=b+c$. The density in
\eqref{EN-eq:continuousgibbs} has terminal marginal density
$e^{(Tb-b)/\varepsilon}=e^{c/\varepsilon}$. Integrating that density
shows $c=0$, proving both marginal identities.
The Gibbs variational inequality gives the dual bound
\[
 F_\varepsilon(A)\le
 \mathbb E_\lambda[\varepsilon\log Z_b]+\int b\,d\nu,
\]
and the displayed allocation attains it. Strict convexity of entropy
makes the allocation unique. Equality of two Gibbs densities forces
their multipliers to differ by a constant, first $\nu$-almost everywhere
and then everywhere on $S$ by continuity.

The terminal marginal identities imply
\[
 \mathop{\rm ess\,inf}_\lambda A\cdot(y-u)
       \le b(y)-b(u)
       \le\mathop{\rm ess\,sup}_\lambda A\cdot(y-u).
\]
Otherwise one of the two likelihood ratios would be strictly larger
at every source point, contradicting equality of their integrals.
At a fixed source point the oscillation of
$y\mapsto A\cdot y-b(y)$ is consequently at most $LD$.
This gives $\vartheta\le r\le\vartheta^{-1}$.

When $\vartheta<1$, write
$r=\vartheta+(1-\vartheta)r'$. Both marginals of $r'$ are one.
The corresponding operator $K'$ is Markov, reversible, and positive,
and expansion gives the retained mixture identity
\begin{equation}\label{EN-eq:sharpgibbsmixture}
 K=\beta\Pi_\nu+\rho_0K',\qquad
 \Pi_\nu f=\int f\,d\nu.
\end{equation}
This is the continuous-kernel form of
\cite[Corollary~26.6]{Ercan}.
It proves the stated centered norm bounds, since stationary Markov
operators contract both norms. The case $\vartheta=1$ gives $K=\Pi_\nu$
directly. Positivity also follows from
$\langle f,Kf\rangle=\mathbb E_\lambda(\int fr\,d\nu)^2$.

For differentiation, use the Banach space
$C_0(S)=\{b\in C(S):\int b\,d\nu=0\}$ and the equation
\[
 \mathcal G(A,b)(y)=\mathbb E_\lambda r(A,b)(\cdot,y)-1=0.
\]
It takes values in $C_0(S)$ and is smooth from
$L^\infty(\lambda;\mathbb R^d)\times C_0(S)$ to $C_0(S)$:
locally all exponentials and normalization factors are uniformly bounded
above and away from zero. At a solution,
\[
 D_b\mathcal G=-\varepsilon^{-1}(I-K).
\]
Equation~\eqref{EN-eq:sharpgibbsmixture} gives a bounded inverse on
$C_0(S)$ by its uniformly convergent Neumann series. The Banach implicit
function theorem proves smooth dependence of the normalized multiplier.
The dual value is therefore smooth in bounded source perturbations.
Differentiating its marginal equation yields
$(I-K)\dot b=d_H$. The second derivative of the dual along the optimizing
multiplier is
\[
 \varepsilon F''=
 \mathbb E_\lambda
   \operatorname{Var}_{r(\omega,\cdot)\nu}
          (H\cdot Y-\dot b(Y)).
\]
Expansion and the marginal derivative give
\eqref{EN-eq:continuousresponse}. The spectral theorem and positivity
of $K$ show that every Green-series correction is nonnegative; the
centered norm bound gives \eqref{EN-eq:continuousgreentail}.
\end{proof}

The following contractions are direct consequences of the retained
mixture identity \eqref{EN-eq:sharpgibbsmixture}. Matrix entropy is one
useful specialization of the general convex-entropy statement.

\begin{corollary}[Complete matrix entropy contraction]
\label{EN-cor:matrixentropy}
Under Theorem~\ref{EN-thm:continuousgreen}, let $G$ be a bounded measurable
field of positive semidefinite matrices of any fixed finite size, and
write $\overline G=\int G\,d\nu$. Define
\[
 \operatorname{Ent}_\nu(G)
 =\int\operatorname{tr}(G\log G)\,d\nu
       -\operatorname{tr}(\overline G\log\overline G),\qquad0\log0=0.
\]
Applying $K$ entrywise gives
\begin{equation}\label{EN-eq:completeentropy}
 \operatorname{Ent}_\nu(KG)\le\rho_0\operatorname{Ent}_\nu(G),
 \qquad
 \operatorname{Ent}_\nu(e^{-t(I-K)}G)
          \le e^{-\beta t}\operatorname{Ent}_\nu(G).
\end{equation}
The bounds hold uniformly in the matrix size. The time parameter in the
second inequality is the time of the displayed generator $I-K$.

More generally, for a convex function $\Phi$ on a finite-dimensional
vector space, set
$\operatorname{Ent}_{\Phi,\nu}(G)=\int\Phi(G)\,d\nu-\Phi(\int G\,d\nu)$
whenever these expressions are finite. Then
\[
 \operatorname{Ent}_{\Phi,\nu}(KG)
       \le\rho_0\operatorname{Ent}_{\Phi,\nu}(G),\qquad
 \operatorname{Ent}_{\Phi,\nu}(e^{-t(I-K)}G)
       \le e^{-\beta t}\operatorname{Ent}_{\Phi,\nu}(G).
\]
For every Banach space $B$, every $1\le p\le\infty$, and every
Bochner-measurable $G\in L^p(\nu;B)$,
\[
 \|KG-\overline G\|_{L^p(\nu;B)}
       \le\rho_0\|G-\overline G\|_{L^p(\nu;B)},\qquad
 \|e^{-t(I-K)}G-\overline G\|_{L^p(\nu;B)}
       \le e^{-\beta t}\|G-\overline G\|_{L^p(\nu;B)}.
\]
\end{corollary}
\begin{proof}
The map $B\mapsto\operatorname{tr}(B\log B)$ is convex on positive
semidefinite matrices. Applying this convexity to
\eqref{EN-eq:sharpgibbsmixture} gives
$\operatorname{Ent}_\nu(KG)\le\rho_0\operatorname{Ent}_\nu(K'G)$.
Conditional Jensen and stationarity give
$\operatorname{Ent}_\nu(K'G)\le\operatorname{Ent}_\nu(G)$.
These arguments apply at every matrix size, proving the first bound.
The identity
$e^{-t(I-K)}=e^{-t}\sum_{n\ge0}t^nK^n/n!$, another application of
convexity, and iteration of the first bound give
$e^{-t}\sum_{n\ge0}t^n\rho_0^n/n!=e^{-\beta t}$.
The same proof uses only convexity, so it applies to every stated
$\Phi$. For the Banach-valued bound, stationarity and conditional
Jensen give $\|K'H\|_{L^p}\le\|H\|_{L^p}$, also for $p=\infty$.
Apply the mixture identity to $H=G-\overline G$ and then use the
same Poisson series. The case $\vartheta=1$ follows with $K=\Pi_\nu$.
\end{proof}

The differentiability statement in Theorem~\ref{EN-thm:continuousgreen}
uses the $L^\infty$ topology. Corollary~\ref{EN-cor:compacttarget} gives
the separate $C^{1,1}$ conclusion on the latent $L^2$ space; no second
Fr\'echet derivative in that topology is needed here.

\subsection{Attainment, exact rates and the zero-temperature limit}

\begin{theorem}[Finite-source entropic calibration]
\label{EN-thm:attainment}
Assume the finite model and $\mu\preceq_{\rm cx}\nu$. For
$\varepsilon>0$, $V_{\xi,\varepsilon}$ attains its minimum if and only
if the martingale polytope $\mathcal P$ contains an array positive in
every source-target entry. Equivalently, the finite endpoint pair is
irreducible: each pair of initial and terminal atoms has positive mass
in some martingale coupling. If this holds and $\nu$ has full affine
span, the centered minimizer is unique and every finite centered start
converges exponentially under gradient flow. If $\kappa$ is the lower curvature modulus on the
initial energy sublevel and $z^*$ is the centered minimizer, then
\[
 \|z_t-z^*\|_p\le e^{-\kappa t}\|z_0-z^*\|_p,\qquad
 \|z_n-z^*\|_p\le
       \prod_{k<n}(1+\kappa h_k)^{-1}\|z_0-z^*\|_p
\]
for the flow and exact proximal steps $h_k>0$, respectively.
Fixed positive steps give geometric convergence. Free gradient
descent converges for
\[
 0<h<8\varepsilon/D^2.
\]
The respective constants on any containing bounded region are the
usual strongly convex constants with
$L_\varepsilon=D^2/(4\varepsilon)$ and the modulus in
\eqref{EN-eq:lower}.

For any approximate regularized minimizer satisfying
$V_{\xi,\varepsilon}(z)\le\inf V_{\xi,\varepsilon}+\delta$, including
when this infimum is not attained,
\begin{equation}\label{EN-eq:latenterror}
 \operatorname{dist}_p(z,S(\xi))
 \le\frac{\varepsilon H(r)+\delta}{\alpha},
 \qquad H(r)=-\sum_jr_j\log r_j,
\end{equation}
where $\alpha$ is the uniform weak-sharpness modulus of the atomic
functional. The order $\varepsilon$ is sharp, as shown below.
\end{theorem}
\begin{proof}
At any finite minimizer the strictly positive Gibbs allocation has
zero calibration residual, so it belongs to $\mathcal P$. Conversely,
if $\mathcal P$ contains a positive array, the unique entropy-regularized
primal optimum is positive: moving slightly toward a positive feasible
array would otherwise strictly improve the objective: the directional
derivative of $-\varepsilon\mathcal D$ is $+\infty$ at a zero entry. Finite-dimensional equality-constrained multiplier
theory on this relative interior yields finite source, target and
martingale multipliers. Eliminating the source multipliers gives
\eqref{EN-eq:dual} and a finite minimizing $z$.

A positive source array projects to a positive endpoint martingale
matrix. Conversely, averaging the finitely many martingale matrices
that give positive mass to the individual endpoint pairs gives one
positive matrix; lifting by $w_s/p_{i(s)}$ gives a positive source
array. This proves the irreducibility equivalence.

Under full affine span, positive feasibility also makes the recession
functional $V_0(z)=\operatorname{MCov}(\mathcal L(z(X)),\nu)-\mathbb E[z\cdot X]$
strictly positive on nonzero centered $z$. To see this, choose a positive
martingale matrix. Equality $V_0(z)=0$ would make its support optimal
for covariance between $z(X)$ and $Y$. Its complete bipartite support
and cyclic monotonicity imply
$(z_i-z_k)\cdot(y_j-y_\ell)=0$ for all indices. Full affine span gives
$z_i=z_k$, hence $z=0$. Compactness of the centered unit sphere gives
$V_0(z)\ge c\|z\|_p$ for some $c>0$. Since
\[
 V_{\xi,\varepsilon}(z)
 \ge V_0(z)-\max_j|y_j|\sum_sw_s|\xi_s|-\varepsilon H(r),
\]
the regularized energy sublevels are bounded. Their curvature is
positive by Theorem~\ref{EN-thm:curvature}. Strong monotonicity gives
$\frac12\frac{d}{dt}\|z_t-z^*\|_p^2\le-\kappa\|z_t-z^*\|_p^2$.
For a proximal step, taking the inner product of
$z_n-z_{n+1}=h_n\nabla V_{\xi,\varepsilon}(z_{n+1})$ with
$z_{n+1}-z^*$ gives
$\|z_n-z^*\|_p\ge(1+\kappa h_n)\|z_{n+1}-z^*\|_p$.
These identities prove uniqueness and the stated rates. Gradient descent at
$0<h<2/L_\varepsilon$ decreases the energy and remains in its initial
bounded sublevel; the usual contraction factor there is
$\max\{|1-h\kappa|,|1-hL_\varepsilon|\}$.

For any coupling to the finite terminal law,
$0\le\mathcal D(\Gamma)\le H(r)$. Consequently
$V_\xi-\varepsilon H(r)\le V_{\xi,\varepsilon}\le V_\xi$.
Since $\inf V_{\xi,\varepsilon}\le P(\xi)$, the hypothesis implies
$V_\xi(z)-P(\xi)\le\varepsilon H(r)+\delta$. Weak sharpness proves
\eqref{EN-eq:latenterror}.
\end{proof}

\begin{theorem}[Canonical selection of the complete conditional law]
\label{EN-thm:selection}
Let the terminal law $\nu$ be finite, let $\mu\preceq_{\mathrm{cx}}\nu$,
and let $\lambda=\mathcal L(X,\Xi)$ be any fixed law with first marginal
$\mu$ and $\mathbb E|\Xi|<\infty$. State dependence and atoms are allowed.
Let $\mathcal P_\lambda$ be the lifted martingale allocations with
$(X,\Xi)\sim\lambda$ and terminal law $\nu$. For every $\varepsilon>0$
there is a unique maximizer
\[
 \Gamma_\varepsilon
 =\operatorname*{argmax}_{\Gamma\in\mathcal P_\lambda}
 \{\mathbb E_\Gamma[\Xi\cdot Y]
                 -\varepsilon D(\Gamma\Vert\lambda\otimes\nu)\}.
\]
As $\varepsilon\downarrow0$, these plans converge in total variation
to the unique minimum-relative-entropy member $\Gamma_\dagger$ of
the covariance-optimal face. Writing $R_\varepsilon(x,\xi)$ and
$R_\dagger(x,\xi)$ for their conditional terminal laws given the complete
source $(x,\xi)$, one has
\[
 D(\Gamma_\dagger\Vert\Gamma_\varepsilon)
 =\int D(R_\dagger(x,\xi)\Vert R_\varepsilon(x,\xi))\,\lambda(dx,d\xi)
 \longrightarrow0.
\]
Their martingale kernels therefore converge in the conditional $W_2$
metric with the initial variable coupled identically. The covariance
loss is $o(\varepsilon)$ and is at most $\varepsilon H(\nu)$ for
every positive temperature.

Writing $D_\varepsilon=D(\Gamma_\varepsilon\Vert\lambda\otimes\nu)$
and $D_\dagger=D(\Gamma_\dagger\Vert\lambda\otimes\nu)$, one has
\begin{equation}\label{EN-eq:entropy-selection}
 2\|\Gamma_\varepsilon-\Gamma_\dagger\|_{\mathrm{TV}}^2
 \le D(\Gamma_\dagger\Vert\Gamma_\varepsilon)
 \le D_\dagger-D_\varepsilon
      -\frac{P_0-\mathbb E_{\Gamma_\varepsilon}[\Xi\cdot Y]}{\varepsilon}
 \longrightarrow0,
\end{equation}
where $P_0$ is the unregularized optimal covariance value and total
variation is half the $L^1$ distance of probability laws.
\end{theorem}
\begin{proof}
Convex order and disintegration give a feasible allocation by making
$\Xi$ and $Y$ conditionally independent given $X$. Fixed marginals give
compactness. The martingale constraint is closed because $X$ and $Y$
lie in the compact convex hull of the finite terminal support. The
covariance objective is continuous by uniform integrability of $|\Xi|$.
Relative entropy is lower semicontinuous and lies between zero and
$H(\nu)$ on every coupling. Strict convexity gives the two stated
unique entropy minimizers.

If $P_0$ is the optimal covariance value, comparison with
$\Gamma_\dagger$ yields
\[
 0\le P_0-\mathbb E_{\Gamma_\varepsilon}[\Xi\cdot Y]
 \le\varepsilon(D_\dagger-D_\varepsilon)\le\varepsilon H(\nu).
\]
Every weak accumulation point is covariance-optimal and has entropy
at most $D_\dagger$. Uniqueness therefore gives weak convergence to
$\Gamma_\dagger$ and $D_\varepsilon\to D_\dagger$.

For the stronger conclusion, let $Q$ be any feasible plan and set
$P=\Gamma_\varepsilon$, $P_t=(1-t)P+tQ$, with $0<t<1$.
Write $D_0$ for relative entropy against the fixed product source and
$c(Q)=\mathbb E_Q[\Xi\cdot Y]$. The entropy-mixture identity gives
\[
 D_0(P_t)=(1-t)D_0(P)+tD_0(Q)
       -(1-t)D(P\Vert P_t)-tD(Q\Vert P_t).
\]
Optimality of $P$ for $c-\varepsilon D_0$, followed by division by
$\varepsilon t$, yields
\[
 \frac{1-t}{t}D(P\Vert P_t)+D(Q\Vert P_t)
 \le D_0(Q)-D_0(P)-\frac{c(Q)-c(P)}{\varepsilon}.
\]
The first term on the left is nonnegative. Letting $t\downarrow0$ and
using lower semicontinuity of relative entropy proves the variational
inequality
\[
 D(Q\Vert\Gamma_\varepsilon)
 \le D_0(Q)-D_\varepsilon
                 -\frac{c(Q)-c(\Gamma_\varepsilon)}{\varepsilon}.
\]
Apply it to $Q=\Gamma_\dagger$ and use Pinsker's inequality to obtain
\eqref{EN-eq:entropy-selection}. The earlier covariance comparison and
$D_\varepsilon\to D_\dagger$ also give the asserted $o(\varepsilon)$
loss. Disintegration over the unchanged source law gives the conditional
relative-entropy identity in the statement.

Write $R_\varepsilon(x,\xi)$ and $R_\dagger(x,\xi)$ for the complete
conditional terminal laws. For laws on a common set of diameter $D$,
maximal coupling gives $W_2^2(P,Q)\le D^2\|P-Q\|_{\rm TV}$. Because the
source marginal is fixed,
\[
 \int W_2^2(R_\varepsilon(x,\xi),R_\dagger(x,\xi))\,\lambda(dx,d\xi)
 \le D^2\|\Gamma_\varepsilon-\Gamma_\dagger\|_{\mathrm{TV}}.
\]
Projecting away $\Xi$ contracts total variation and gives, for the
endpoint martingale laws $\pi_\varepsilon,\pi_\dagger$,
\[
 \int W_2^2((\pi_\varepsilon)_x,(\pi_\dagger)_x)\,\mu(dx)
 \le D^2\|\Gamma_\varepsilon-\Gamma_\dagger\|_{\mathrm{TV}}.
\]
These comparisons retain an identical coupling of the initial
variable, and hence also imply convergence in adapted $W_2$.
\end{proof}
\subsection{Every finite target calibrates without dual attainment}
\label{EN-sec:global-output}
The finite-source attainment criterion in Theorem~\ref{EN-thm:attainment}
does not restrict convergence of the terminal allocation. At any positive
temperature, every finite target admits complete conditional-law
calibration. An exact relative-entropy identity makes the variational
gap itself a certificate of the entire output law.

\begin{theorem}[Exact relative-entropy gap and complete output calibration]
\label{EN-thm:global-output}
Let $\nu=\sum_{j=1}^m r_j\delta_{y_j}$ be any finite law with positive
weights, let $\mu\preceq_{\rm cx}\nu$, and let
$\lambda=\mathcal L(X,\Xi)$ have first marginal $\mu$ and
$\mathbb E|\Xi|<\infty$. Fix $\varepsilon>0$. For a target-feasible
allocation $\Gamma\in\Pi(\lambda,\nu)$, put
\[
 J_\varepsilon(\Gamma)
 =\mathbb E_\Gamma[\Xi\cdot Y]
                -\varepsilon D(\Gamma\Vert\lambda\otimes\nu),
 \qquad
 p_\varepsilon=\max_{\Gamma\in\mathcal P_\lambda}
                         J_\varepsilon(\Gamma).
\]
There is a unique maximizer $\Gamma_*$ in the lifted martingale set
$\mathcal P_\lambda$, and
\begin{equation}\label{EN-eq:global-duality}
 p_\varepsilon
 =\inf_{Z\in L^2(\mu)} V_{\Xi,\varepsilon}(Z).
\end{equation}
For every $Z\in L^2(\mu)$, let $\Gamma_Z$ be its unique Gibbs
allocation, retaining the complete source $(X,\Xi)$. Then
\begin{equation}\label{EN-eq:exact-KL-gap}
 \boxed{\quad
 \varepsilon D(\Gamma_*\Vert\Gamma_Z)
            =V_{\Xi,\varepsilon}(Z)-p_\varepsilon.
 \quad}
\end{equation}
In particular, this relative entropy is finite. If $R_*$ and $R_Z$
are the conditional terminal laws given $(x,\xi)$, then
\begin{align}
 D(\Gamma_*\Vert\Gamma_Z)
   &=\int D(R_*(x,\xi)\Vert R_Z(x,\xi))\,\lambda(dx,d\xi),
       \label{EN-eq:fullsource-KL}\\
 2\|\Gamma_Z-\Gamma_*\|_{\rm TV}^2
   &\le\frac{V_{\Xi,\varepsilon}(Z)-p_\varepsilon}{\varepsilon},
       \label{EN-eq:global-TV}\\
 \int W_2^2(R_Z,R_*)\,d\lambda
   &\le D^2\|\Gamma_Z-\Gamma_*\|_{\rm TV},
       \label{EN-eq:global-kernel-W2}
\end{align}
where $D$ is the diameter of the terminal support.

From every $L^2$ initial variable, the gradient flow and the exact
proximal iteration with arbitrary positive steps and divergent
cumulative step time satisfy
\begin{equation}\label{EN-eq:global-output-convergence}
 D(\Gamma_*\Vert\Gamma_{Z_s})\longrightarrow0,
 \qquad
 \|\mathbb E_{\Gamma_{Z_s}}[Y\mid X]-X\|_2\longrightarrow0.
\end{equation}
Here $s=t$ for the flow and $s=\sum_{k<n}h_k$ at the $n$th proximal
iterate. The complete source kernels converge in integrated total
variation and conditional $W_2$, as do their endpoint projections.
For every comparison point $U\in L^2(\mu)$,
\begin{equation}\label{EN-eq:global-output-EVI}
 D(\Gamma_*\Vert\Gamma_{Z_s})
 \le\frac1{\varepsilon}
       \left(V_{\Xi,\varepsilon}(U)-p_\varepsilon
                      +\frac{\|Z_0-U\|_2^2}{2s}\right).
\end{equation}
If an $L^2$ minimizer $Z_*$ exists, the sharper estimate is
\begin{equation}\label{EN-eq:global-output-sharp}
 D(\Gamma_*\Vert\Gamma_{Z_s})
       \le\frac{\|Z_0-Z_*\|_2^2}{4\varepsilon s}.
\end{equation}
No irreducibility, interior-support, reference nondegeneracy or affine
independence assumption is required for these conclusions. Finite
attainment of the dual infimum in \eqref{EN-eq:global-duality} is
unnecessary for \eqref{EN-eq:global-output-convergence}.
\end{theorem}

\begin{proof}
The feasible allocations form a compact set for weak convergence.
The conditional-mean constraint is closed because $X$ and $Y$ belong
to the compact convex hull of the finite terminal support. The cost
$\mathbb E_\Gamma[\Xi\cdot Y]$ is continuous on this set: truncate
$\Xi$ and use its fixed integrable marginal to bound the tail uniformly.
Relative entropy is lower semicontinuous, is bounded above by $H(\nu)$,
and is strictly convex in the conditional kernel. Thus the primal
maximum exists and is unique, as in Theorem~\ref{EN-thm:selection}.

Here are the duality details, including possible nonattainment. Set
$h_\Gamma(X)=\mathbb E_\Gamma[Y\mid X]$ and
$B=\max_j|y_j|\,\mathbb E|\Xi|+\varepsilon H(\nu)$. The set
\[
 \mathcal C=\{(h_\Gamma,c):\Gamma\in\Pi(\lambda,\nu),
                       \ -B\le c\le J_\varepsilon(\Gamma)\}
\]
is convex and compact in $L^2(\mu)_{\rm weak}\times\mathbb R$.
To verify compactness of its first coordinate, pass bounded continuous
tests of $X$ under weak convergence, then approximate arbitrary
$L^2(\mu)$ tests using the uniform bound on $h_\Gamma$. The preceding
cost continuity and entropy lower semicontinuity pass its upper
inequality. The covariance envelope is
\[
 V_{\Xi,\varepsilon}(Z)
       =\max_{(h,c)\in\mathcal C}\{\langle Z,h-X\rangle+c\}.
\]
Separate $(X,p_\varepsilon+\delta)$ from the closed convex set
$\mathcal C-(\{0\}\times[0,\infty))$. The coefficient of the last
coordinate in a strict separator is positive: it is nonnegative by
downward closure, and it cannot vanish because $(X,p_\varepsilon)$
belongs to the set. Dividing by it gives some $Z\in L^2(\mu)$ with
$V_{\Xi,\varepsilon}(Z)<p_\varepsilon+\delta$. Weak duality supplies
the opposite bound, proving \eqref{EN-eq:global-duality}. This is the
entropy version of the compact allocation-envelope argument in
\cite[Theorem~7.1]{ErcanBassFlow}.

For fixed $Z$, write $A=Z(X)+\Xi$. Its target multiplier $b$ minimizes
\[
 \mathbb E\,\varepsilon\log
       \sum_jr_j e^{(A\cdot y_j-b_j)/\varepsilon}
                                      +\sum_jr_jb_j.
\]
This finite-dimensional objective is strictly convex modulo constants.
In the gauge $\min_jb_j=0$, it is at least
\[
 -\max_j|y_j|\,\mathbb E|A|+
       \varepsilon\log(\min_jr_j)+(\min_jr_j)\max_jb_j.
\]
It therefore attains a finite multiplier, and its gradient equations
enforce the target masses. Put
\[
 a(A)=\varepsilon\log\sum_jr_j
                 e^{(A\cdot y_j-b_j)/\varepsilon},\qquad
 R_{Z,j}=r_j e^{(A\cdot y_j-b_j-a(A))/\varepsilon}.
\]
The kernel is strictly positive and is the unique optimal allocation.
Moreover $|a(A)|\le \max_j|y_j|\,|A|+C_b$, so
$\log(R_{Z,j}/r_j)$ is integrable under every target-feasible
allocation. Integrating its exact expression and cancelling the fixed
source and target marginals gives, for every $Q\in\Pi(\lambda,\nu)$,
\[
 \varepsilon D(Q\Vert\Gamma_Z)
  =V_{\Xi,\varepsilon}(Z)-J_\varepsilon(Q)
                    -\langle Z,h_Q-X\rangle.
\]
Set $Q=\Gamma_*$, whose conditional mean is $X$, to obtain
\eqref{EN-eq:exact-KL-gap}. Disintegration, Pinsker's inequality, and
the maximal-coupling bound for a set of diameter $D$ prove
\eqref{EN-eq:fullsource-KL}--\eqref{EN-eq:global-kernel-W2}.

The functional is convex and $C^{1,1}$ on $L^2(\mu)$ by
Corollary~\ref{EN-cor:compacttarget}; its gradient is the calibration
residual of $\Gamma_Z$. Hence its global flow and all exact proximal
steps exist uniquely. Writing $f=V_{\Xi,\varepsilon}$, the subgradient
inequality gives, along either evolution,
\[
 f(Z_s)-p_\varepsilon
 \le f(U)-p_\varepsilon+\frac{\|Z_0-U\|_2^2}{2s}.
\]
For the flow, integrate the squared-distance identity and use decreasing
energy. For proximal steps, sum
\[
 \|Z_{n+1}-U\|_2^2
 \le\|Z_n-U\|_2^2-2h_n(f(Z_{n+1})-f(U))
\]
and again use decreasing energy. The exact gap identity proves
\eqref{EN-eq:global-output-EVI}. First let $s\to\infty$ and then
let $f(U)\downarrow p_\varepsilon$. This proves reverse-relative-entropy
convergence and therefore all the stated kernel convergence claims.
A maximal coupling of the conditional terminal laws also gives
\[
 \|\mathbb E_{\Gamma_{Z_s}}[Y\mid X]-X\|_2^2
       \le D^2\|\Gamma_{Z_s}-\Gamma_*\|_{\rm TV},
\]
which proves the residual assertion. Projection over $\Xi$ contracts
total variation and retains the identical initial variable.

For clarity, the sharper attained-minimum bound follows from the
standard convex-flow and proximal Lyapunov calculation
\cite{TaylorHendrickxGlineur2017,ErcanBassFlow}. Write
$d_s=\|Z_s-Z_*\|_2$, $e_s=f(Z_s)-p_\varepsilon$ and
$g_s=\|\nabla f(Z_s)\|_2$. Convexity gives $e_s\le d_sg_s$.
For the flow, $g_s$ is nonincreasing, $e'_s=-g_s^2$, and
\[
 \frac{d}{ds}(d_s^2+2se_s+s^2g_s^2)
 =2(e_s-\langle\nabla f(Z_s),Z_s-Z_*\rangle)
                      +s^2\frac{d}{ds}g_s^2\le0
\]
in the measure sense. For a proximal step from cumulative time $s$
to $s+h$, convexity and its optimality equation give
\[
 e_s-e_{s+h}\ge h g_{s+h}^2,\qquad
 d_s^2-d_{s+h}^2\ge2h e_{s+h}+h^2g_{s+h}^2,
 \qquad g_{s+h}\le g_s.
\]
Adding these inequalities shows that the same Lyapunov quantity is
nonincreasing at proximal times; at the first step it is at most
$d_0^2$. Finally
$d_s^2+s^2g_s^2\ge2sd_sg_s\ge2se_s$, so
$4se_s\le d_0^2$. Divide by $\varepsilon$ and apply
\eqref{EN-eq:exact-KL-gap} to obtain
\eqref{EN-eq:global-output-sharp}.
\end{proof}

The identity \eqref{EN-eq:exact-KL-gap} holds at every latent variable,
independently of the method used to choose it. It gives an exact
certificate for the complete conditional output even when the
minimizing latent variables escape to infinity. The direction of the
relative entropy is essential: a boundary martingale may have forced
zero entries while every finite Gibbs allocation is strictly positive.

\section{Sharp entropy limits and vanishing reference amplitude}

Return to the finite source of Section~\ref{sec:atomic-model}.
Write $\rho_{sj}=w_sr_j$, so the relative entropy
$D(\Gamma\Vert\rho)=\mathcal D(\Gamma)$ satisfies
$0\le D(\Gamma\Vert\rho)\le H(\nu)$.
For $\lambda\ge0$ and $\varepsilon>0$, define
\begin{align*}
 V_{\lambda,\varepsilon}(z)
 &=\max_{\Gamma\in\mathcal T}
   \left\{\sum_{s,j}\Gamma_{sj}(z_{i(s)}+\lambda\xi_s)\cdot y_j
         -\varepsilon D(\Gamma\Vert\rho)\right\}
   -\sum_i p_i z_i\cdot x_i,\\
 \Gamma_{\lambda,\varepsilon}
 &=\argmax_{\Gamma\in\mathcal P}
   \{\lambda c(\Gamma)-\varepsilon D(\Gamma\Vert\rho)\},
 \qquad c(\Gamma)=\sum_{s,j}\Gamma_{sj}\xi_s\cdot y_j.
\end{align*}
The primal optimizer exists and is unique for every nonempty $\mathcal P$, because the feasible set is compact and relative entropy is strictly convex. Theorem~\ref{EN-thm:selection} already gives the zero-temperature
selection. We now retain the reference amplitude as a second parameter
and compare the latent calibration with the actual endpoint laws.

\begin{proposition}[Sharp first-order latent approximation]
\label{prop:atomic-entropy-rate}
The order $\varepsilon$ in \eqref{EN-eq:latenterror} is sharp even
for irreducible interior endpoint data with a strictly positive
feasible martingale array. In the example below the centered
regularized minimizer has distance $(\varepsilon/2)\log3$ from
the unique unregularized minimizer.
\end{proposition}
\begin{proof}
Take
\[
 \mu=\tfrac12(\delta_{-1/4}+\delta_{1/4}),\qquad
 \nu=\tfrac14\delta_{-1}+\tfrac12\delta_0+\tfrac14\delta_1,
 \qquad q_i=\delta_0.
\]
In centered coordinates $(-z,z)$, the hard functional is
\[
 V_0(z)=\tfrac12|z|-\tfrac14z,
 \qquad S(0)=\{0\},\qquad\alpha=\tfrac14.
\]
The entropy-regularized covariance is
\begin{equation}\label{eq:atomic-entropy-cosh}
 F_\varepsilon(z)=\frac\varepsilon2\log\cosh(z/\varepsilon).
\end{equation}
To verify this identity directly, use the finite transport dual. Put
\[
 \beta_{-1}=\beta_1=\varepsilon\log\cosh(z/\varepsilon),
 \qquad\beta_0=0.
\]
For either source row, the Gibbs partition function equals one. The resulting target masses are $1/4,1/2,1/4$, so these multipliers attain the dual minimum. Its value is $\sum_jr_j\beta_j$, giving~\eqref{eq:atomic-entropy-cosh}. Hence
\[
 V_\varepsilon(z)=\frac\varepsilon2\log\cosh(z/\varepsilon)-\frac z4,
 \qquad z_\varepsilon=\varepsilon\operatorname{arctanh}(1/2)
                         =\frac\varepsilon2\log3.
\]
The optimal endpoint martingale matrix is
\[
 \begin{pmatrix}
 3/16&1/4&1/16\\
 1/16&1/4&3/16
 \end{pmatrix}.
\]
Every entry is positive, and both initial atoms lie strictly inside the terminal convex hull. The positive conditional terminal supports give irreducibility.
\end{proof}

\begin{theorem}[Two vanishing parameters]\label{thm:atomic-two-limits}
Assume $\mathcal P\ne\varnothing$. For $\lambda>0$,
\begin{equation}\label{eq:atomic-two-scaling}
 \Gamma_{\lambda,\varepsilon}=\Gamma_{1,\varepsilon/\lambda},
 \qquad
 V_{\lambda,\varepsilon}(\lambda z)
       =\lambda V_{1,\varepsilon/\lambda}(z).
\end{equation}
Let $\lambda_n>0$, $\varepsilon_n>0$ and write $\tau_n=\varepsilon_n/\lambda_n$. Then the primal arrays converge in total variation as follows:
\begin{enumerate}
 \item If $\tau_n\to\tau\in(0,\infty)$, then
       $\Gamma_{\lambda_n,\varepsilon_n}\to\Gamma_{1,\tau}$.
 \item If $\tau_n\to0$, they converge to the unique minimizer of
       $D(\cdot\Vert\rho)$ on the covariance-optimal face
       $\{\Gamma\in\mathcal P:c(\Gamma)=\max_{\mathcal P}c\}$.
 \item If $\tau_n\to\infty$, they converge to the unique minimizer of
       $D(\cdot\Vert\rho)$ on all of $\mathcal P$.
\end{enumerate}
The actual endpoint martingale matrices, obtained by summing the reference labels, converge in the same sense.

If $\nu$ has full affine span and $\mathcal P$ contains a strictly positive array, every centered entropic minimizer satisfies
\begin{equation}\label{eq:atomic-latent-collapse}
 \|z_{\lambda,\varepsilon}\|_p
 \le\frac{2\lambda B+\varepsilon H(\nu)}{\alpha},
 \qquad B=\max_{\Gamma\in\mathcal T}|c(\Gamma)|.
\end{equation}
Thus all these latent vectors converge to zero when $\lambda+\varepsilon\to0$, although the limiting martingale laws can depend on the limiting ratio $\varepsilon/\lambda$.
\end{theorem}

\begin{proof}
Divide the primal objective by $\lambda$ to obtain the first identity in~\eqref{eq:atomic-two-scaling}. Substituting $\lambda z$ in the lifted functional gives the second identity.

All arrays lie in the compact polytope $\mathcal P$. For finite positive $\tau$, the objective varies uniformly with $\tau$, so every cluster point maximizes the limiting strictly concave objective. Its maximizer is unique.

The case $\tau\downarrow0$ follows from
Theorem~\ref{EN-thm:selection}, applied to this fixed finite source.
For $\tau\to\infty$, divide the objective by $\tau$; uniform convergence
to $-D$ and uniqueness prove the third case. Coordinate convergence
on a fixed finite set is total-variation convergence, and
marginalization is a total-variation contraction.

For~\eqref{eq:atomic-latent-collapse}, first observe that the zero-reference hard functional $V_{0,0}$ has $S(0)=\{0\}$ on $H_0$. To see this, let $\Gamma^+\in\mathcal P$ be strictly positive. If $V_{0,0}(z)=0$, then the linear covariance functional attains its maximum over $\mathcal T$ at the relative-interior point $\Gamma^+$. It is therefore constant on the affine hull of $\mathcal T$. Evaluating it on the usual four-entry transport cycles gives
\[
 (z_{i(s)}-z_{i(t)})\cdot(y_j-y_k)=0
 \quad\text{for every }s,t,j,k.
\]
Full affine span of $\nu$ implies that every $z_i$ is the same vector. Centering then gives $z=0$. The uniform error bound therefore yields $V_{0,0}(z)\ge\alpha\|z\|_p$.

For every $z$,
\[
 V_{\lambda,\varepsilon}(z)
 \ge V_{0,0}(z)-\lambda B-\varepsilon H(\nu),
 \qquad V_{\lambda,\varepsilon}(0)\le\lambda B.
\]
Comparing a minimizer with zero proves~\eqref{eq:atomic-latent-collapse}. Attainment and uniqueness follow from
Theorem~\ref{EN-thm:attainment}.
\end{proof}

\begin{corollary}[The iterated limits need not commute]\label{cor:atomic-noncommuting}
In the eight-cone example, fix the reference amplitudes $(u,v)=(2,1)$ and multiply both by $\lambda$. Taking $\varepsilon\downarrow0$ first, followed by $\lambda\downarrow0$, gives the endpoint martingale matrix
\[
 \pi^{\rm cov}=\begin{pmatrix}
 1/4&1/8&1/8\\
 0&3/8&1/8
 \end{pmatrix}.
\]
Taking $\lambda\downarrow0$ first, followed by $\varepsilon\downarrow0$, gives
\[
 \pi^{\rm ent}=\begin{pmatrix}
 3/16&1/4&1/16\\
 1/16&1/4&3/16
 \end{pmatrix}.
\]
These two laws have total-variation distance $1/4$. Both have the same prescribed endpoint marginals and satisfy the martingale condition. Along both limiting procedures the centered latent vectors tend to zero.
\end{corollary}

\begin{proof}
For $(u,v)=(2,1)$ the unique covariance-optimal source array is
\[
 \Gamma^{\rm cov}=\begin{pmatrix}
 1/4&0&0\\
 0&1/8&1/8\\
 0&1/4&0\\
 0&1/8&1/8
 \end{pmatrix}.
\]
For completeness, write $A$ for the total mass assigned to $Y=-1$ from the left initial atom. Its martingale constraint gives total left mass $A-1/8$ at $Y=1$, while $1/8\le A\le1/4$. At positive reference amplitudes, maximizing within each initial row gives the covariance value
\[
 u(2A-1/8)+v(5/8-2A).
\]
When $u>v>0$, its unique maximum occurs at $A=1/4$, and the strict ordering of the two reference slots fixes the displayed array. Marginalization gives $\pi^{\rm cov}$.

At zero reference, the entropy minimizer splits each initial row equally between its two reference labels. Proposition~\ref{prop:atomic-entropy-rate} gives its endpoint matrix $\pi^{\rm ent}$. Thus the source array has left rows $(3/32,1/8,1/32)$ and right rows $(1/32,1/8,3/32)$. Theorem~\ref{thm:atomic-two-limits} identifies the two iterated limits. Summing the six absolute matrix differences and dividing by two gives $1/4$. Equation~\eqref{eq:atomic-latent-collapse} proves the latent assertion.
\end{proof}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\textwidth]{Atomic-Bass-Limits.pdf}
 \caption{Two distinct selections remain visible after calibration.
 Left: along a ray $\varepsilon/\lambda=\tau$, the complete regularized
 plan is constant, while every centered latent minimizer tends to zero
 at the origin. The two axes select the covariance face and the
 minimum-entropy martingale, respectively.
 Right: posterior laws of the three explicit experiments
 $\pi^L,\pi^E,\pi^R$ in Proposition~\ref{prop:atomic-Blackwell}.
 Dot areas record probability masses. The two dotted thresholds yield
 the separating decision problems.}
 \label{fig:atomic-limits}
\end{figure}
\section{Optimal Bass couplings can be Blackwell-incomparable}
\label{sec:atomic-information}
A martingale array also defines a statistical experiment: the initial
label is the state, and the terminal label is the observation. For two
joint matrices with the same state prior, write $\pi^A\succeq_B\pi^B$
if a row-stochastic matrix $K$ satisfies $\pi^AK=\pi^B$. This is the
Blackwell order, which compares the attainable values of all decision
problems \cite{Blackwell1953}. The September manuscript develops its
posterior and calibration connections in \cite[Sections~26--30]{Ercan}.
The following example keeps the reference
and both endpoint laws fixed throughout the comparison.

\begin{proposition}[One covariance-optimal family with no greatest experiment]
\label{prop:atomic-Blackwell}
Take the endpoint laws of the eight-cone example and the independent
reference $q=\tfrac12(\delta_{-1}+\delta_1)$. Every endpoint martingale
matrix is the projection of a covariance-optimal reference array.
Among these endpoint experiments there is no Blackwell-greatest member.
In particular the two matrices
\begin{equation}\label{eq:atomic-extreme-plans}
 \pi^L=\begin{pmatrix}1/4&1/8&1/8\\0&3/8&1/8\end{pmatrix},
 \qquad
 \pi^R=\begin{pmatrix}1/8&3/8&0\\1/8&1/8&1/4\end{pmatrix}
\end{equation}
are Blackwell-incomparable. Both dominate the zero-temperature
entropy-selected matrix
\begin{equation}\label{eq:atomic-entropy-middle}
 \pi^E=\begin{pmatrix}3/16&1/4&1/16\\1/16&1/4&3/16\end{pmatrix}.
\end{equation}
The two simulations are given explicitly by
\[
 K_L=\begin{pmatrix}1/2&1/2&0\\0&1/2&1/2\\1/2&1/2&0\end{pmatrix},
 \qquad
 K_R=\begin{pmatrix}0&1/2&1/2\\1/2&1/2&0\\0&1/2&1/2\end{pmatrix},
 \qquad \pi^LK_L=\pi^E=\pi^RK_R.
\]
\end{proposition}

\begin{proof}
The marginal and martingale equations give the complete family
\begin{equation}\label{eq:atomic-endpoint-family}
 \pi(A)=\begin{pmatrix}
 A&5/8-2A&A-1/8\\
 1/4-A&2A-1/8&3/8-A
 \end{pmatrix},\qquad 1/8\le A\le1/4.
\end{equation}
For each such $A$, its lift to source labels
$(x_-,\xi_-),(x_-,\xi_+),(x_+,\xi_-),(x_+,\xi_+)$ is
\[
 \Gamma(A)=\begin{pmatrix}
 A&1/4-A&0\\
 0&3/8-A&A-1/8\\
 1/4-A&A&0\\
 0&A-1/8&3/8-A
 \end{pmatrix}.
\]
The source row sums are $1/4$, the target masses are $(1/4,1/2,1/4)$,
and summing source rows gives \eqref{eq:atomic-endpoint-family}.
Its reference covariance equals $1/2$, which is the upper bound
$\mathbb E|Y|$ because $|\Xi|=1$. Hence every displayed lift is optimal.

Write $P$ for the posterior probability of the state $x_-$ after the
terminal observation, and set $t=4A\in[1/2,1]$. The posterior law has
values and masses
\begin{equation}\label{eq:atomic-posterior-law}
 \mathcal L(P)=\tfrac14\delta_t+\tfrac12\delta_{5/4-t}
                         +\tfrac14\delta_{t-1/2}.
\end{equation}
Its mean is $1/2$ and its variance is
\[
 \operatorname{Var}(P)=(t-3/4)^2+1/32\le3/32,
\]
with equality only at $t=1/2$ and $t=1$. These two endpoints give
$\pi^R$ and $\pi^L$.

Under a garbling, the new posterior is the conditional expectation
of the old posterior given the garbled observation. Consequently the
expectation of every convex function of the posterior can only decrease.
For $\varphi_+(p)=(p-4/5)_+$, the values under $\pi^L$ and $\pi^R$
are $1/20$ and zero. For $\varphi_-(p)=(1/5-p)_+$, they are zero
and $1/20$. Each hinge is the value of a two-action decision problem:
one action pays zero and the other has the indicated affine posterior
payoff. Thus neither experiment dominates the other.

If a member of \eqref{eq:atomic-endpoint-family} dominated both,
its posterior variance would be at least $3/32$. It would therefore
be one of the two incomparable endpoints. This proves nonexistence
of a greatest member. Direct multiplication verifies the stated
stochastic matrices and their two simulations.

It remains to identify the entropy selection for this same fixed
reference. Equality in $\Xi Y\le|Y|$ requires every nonzero terminal
value to have the same sign as its reference label. Thus every
covariance-optimal source array has precisely the form $\Gamma(A)$.
Its entropy derivative on the open interval is
\[
 \frac{d}{dA}\mathcal D(\Gamma(A))
 =2\log\frac{A(A-1/8)}{(1/4-A)(3/8-A)}.
\]
The derivative vanishes exactly at $A=3/16$. Strict convexity gives
the unique entropy minimum there, whose endpoint projection is
\eqref{eq:atomic-entropy-middle}. The selection theorem therefore
identifies $\pi^E$ as the zero-temperature limit for this fixed
reference as well.
\end{proof}

Here the unique centered latent minimizer is $z=0$, by
\eqref{eq:atomic-example} with $u=v=1$, and every displayed endpoint
law has optimal reference covariance $1/2$. Thus a unique latent
calibration can encode Blackwell-incomparable terminal experiments.
Entropy selects the stated midpoint by its convex optimization
criterion, while the complete optimal family has no greatest experiment.

\begin{theorem}[Complete Blackwell order of the optimal family]
\label{thm:atomic-Blackwell-order}
For the fixed-reference model of Proposition~\ref{prop:atomic-Blackwell},
write $\pi_t=\pi(t/4)$ for $1/2\le t\le1$, and put
\[
 I_1=[1/2,5/8],\qquad I_2=[5/8,7/8],\qquad I_3=[7/8,1].
\]
Besides the identity relations $s=t$, the complete Blackwell order is
given by the following table. Endpoints of the intervals are included.
\[
\begin{array}{c|c|c}
 \text{source parameter }s&\text{target parameter }t&
            \pi_s\succeq_B\pi_t\\ \hline
 I_1&I_1&s\le t\\
 I_3&I_3&s\ge t\\
 I_1&I_2&s+t\le5/4\\
 I_3&I_2&s+t\ge7/4
\end{array}
\]
All other pairs with $s\ne t$ are incomparable unless the reverse
relation appears in this table.

The maximal experiments are exactly $\pi_{1/2}$ and $\pi_1$.
The minimal experiments are exactly
$\{\pi_t:5/8\le t\le7/8\}$, and distinct members of this interval are
pairwise incomparable. Thus the family has neither a greatest nor a
least experiment. The entropy-selected member $\pi_{3/4}$ uniquely
minimizes posterior variance, but it is one member of the full
interval of minimal experiments.
\end{theorem}

\begin{proof}
The posterior law of $\pi_t$ is
\[
 \eta_t=\tfrac14\delta_t+\tfrac12\delta_{5/4-t}
                       +\tfrac14\delta_{t-1/2}.
\]
For binary states, Blackwell comparison is equivalent to convex order
of posterior laws \cite{Blackwell1953,Strassen1965}. In this finite
setting the sufficiency can be seen directly. A martingale coupling
of source posterior $U$ and target posterior $V$ with
$\mathbb E[U\mid V]=V$ gives a garbling from $U$ to $V$. The conditional
probability of the left state after this garbling is $V$, so the
posterior experiment is reproduced. If several terminal labels have
the same posterior, one finally samples their prescribed proportions
conditional on that posterior. The necessity is conditional Jensen,
as in Proposition~\ref{prop:atomic-Blackwell}.

All $\eta_t$ have mean $1/2$. Put
$Q_t(u)=\int_0^u F_{\eta_t}^{-1}(v)\,dv$. The scalar convex-order
criterion is
$\eta_s\succeq_{\rm cx}\eta_t$ if and only if
$Q_s(u)\le Q_t(u)$ for every $0\le u\le1$. Every quantile breakpoint
here is a multiple of $1/4$. Thus it suffices to compare the three
entries in the exact table
\[
\begin{array}{c|ccc}
 t\text{ belongs to}&Q_t(1/4)&Q_t(1/2)&Q_t(3/4)\\ \hline
 I_1&t/4-1/8&t/2-1/8&t/4+3/16\\
 I_2&t/4-1/8&3/16&1/2-t/4\\
 I_3&5/16-t/4&5/8-t/2&1/2-t/4
\end{array}
\]
because the integrated quantiles are affine between consecutive
breakpoints. The formulas agree on overlapping interval endpoints.

Within $I_1$, all three entries increase with $t$, giving the order
$s\le t$. Within $I_3$, they decrease, giving $s\ge t$. Within $I_2$,
the first increases and the third decreases, so both comparisons hold
only when $s=t$. For $s\in I_1$, $t\in I_2$, the first two comparisons
follow from the interval constraints; the third is precisely
$s+t\le5/4$. Reflection of a posterior through $p\mapsto1-p$ sends
$\eta_t$ to $\eta_{3/2-t}$ and preserves convex order, giving the
$I_3$-to-$I_2$ condition.

The first quantile entry rules out $I_3$-to-$I_1$ comparison, while
the third rules out $I_1$-to-$I_3$ comparison. An $I_2$ source can
dominate a target in $I_1$ only at their shared endpoint, by the first
entry, and a target in $I_3$ only at their shared endpoint, by the third.
This proves the complete table.

Every member of $I_1$ except its left endpoint is dominated by
$\pi_{1/2}$, and every member of $I_3$ except its right endpoint is
dominated by $\pi_1$. A parameter in $I_2$ is dominated by
$\pi_{1/2}$ when $t\le3/4$ and by $\pi_1$ when $t\ge3/4$.
Hence only the two endpoints are maximal. Every parameter in $I_1$
strictly below $5/8$ dominates $\pi_{5/8}$, and every parameter in
$I_3$ strictly above $7/8$ dominates $\pi_{7/8}$. The order table
therefore identifies the whole minimal interval. Its pairwise
incomparability excludes a least member. Finally
$\operatorname{Var}(\eta_t)=(t-3/4)^2+1/32$ gives the variance
assertion and Proposition~\ref{prop:atomic-Blackwell} identifies the
entropy selection.
\end{proof}

For a concrete failure of leastness, the convex payoff
$(p-2/3)_+$ has expectation $1/48$ under $\eta_{3/4}$ and zero
under $\eta_{5/8}$. Thus the entropy-selected experiment is not a
garbling of every other covariance-optimal experiment.
\section{Exactly when entropy is additive reference noise}
\label{sec:atomic-noise}
Independent Gumbel perturbations give the classical random-utility
representation of the log-partition function and its Gibbs choice
probabilities \cite{HazanJaakkola2012,MaddisonEtAl2014}. To use that
identity as a Bass reference, the utility perturbations must come from
one vector added to the source. The geometry of the terminal support
determines exactly when this is possible.

\begin{theorem}[Additive reference representation and the simplex criterion]
\label{thm:atomic-simplex-noise}
Let $y_1,\ldots,y_m$ be distinct points of $\mathbb R^d$, with $m\ge2$,
and fix $\varepsilon>0$. There exists an integrable centered random
vector $\eta_\varepsilon$ such that, for every $a\in\mathbb R^d$ and
$c\in\mathbb R^m$,
\begin{equation}\label{eq:atomic-noise-max}
 \mathbb E\max_j\{(a+\eta_\varepsilon)\cdot y_j-c_j\}
 =\varepsilon\log\sum_j e^{(a\cdot y_j-c_j)/\varepsilon}
\end{equation}
if and only if $y_1,\ldots,y_m$ are affinely independent.

In that case put $B=[y_1-y_m,\ldots,y_{m-1}-y_m]$ and
$E=\operatorname{range}B$. For independent standard Gumbel variables,
whose distribution function is $\mathbb P(G_j\le g)=e^{-e^{-g}}$,
one may take
\begin{equation}\label{eq:atomic-simplex-noise}
 \eta_\varepsilon
 =\varepsilon B(B^{\mathsf T}B)^{-1}
       (G_1-G_m,\ldots,G_{m-1}-G_m)^{\mathsf T}.
\end{equation}
This law has every finite moment and a positive smooth density on $E$.
Its law is the unique law supported on $E$ satisfying
\eqref{eq:atomic-noise-max}. More generally, that identity determines
the law of the orthogonal projection of the noise onto $E$.

Let $\nu=\sum_jr_j\delta_{y_j}$, with every $r_j>0$, and let $A$ be
any integrable random vector on an arbitrary fixed probability source
$(\Omega,\lambda)$. Write
\[
 F_{\nu,\varepsilon}(A)
 =\sup_{\substack{R_j\ge0,\ \sum_jR_j=1\\\mathbb E R_j=r_j}}
 \mathbb E\sum_j R_j\left(A\cdot y_j
                    -\varepsilon\log\frac{R_j}{r_j}\right),
 \qquad H(\nu)=-\sum_jr_j\log r_j.
\]
Taking $\eta_\varepsilon$ independent of the complete source gives
\begin{equation}\label{eq:atomic-simplex-functional}
 F_{\nu,\varepsilon}(A)
 =\operatorname{MCov}(\mathcal L(A+\eta_\varepsilon),\nu)
       -\varepsilon H(\nu).
\end{equation}
There is a unique multiplier $c$ modulo constants such that
\begin{equation}\label{eq:atomic-simplex-allocation}
 Y= y_{\argmax_j\{(A+\eta_\varepsilon)\cdot y_j-c_j\}}
 \quad\text{satisfies}\quad \mathcal L(Y)=\nu.
\end{equation}
The maximizer is almost surely unique. Conditional on the full source,
its probabilities are exactly
\[
 R_j=\frac{e^{(A\cdot y_j-c_j)/\varepsilon}}
                {\sum_k e^{(A\cdot y_k-c_k)/\varepsilon}},
\]
the unique entropy-optimal kernel. Thus this representation preserves
every source label and the complete conditional allocation.
\end{theorem}

\begin{proof}
Suppose first that $B$ has rank $m-1$. Standard Gumbel variables are
integrable, and their differences have mean zero, so
\eqref{eq:atomic-simplex-noise} is integrable and centered. If
$u_j=a\cdot y_j-c_j$, then
\[
 \max_j\{(a+\eta_\varepsilon)\cdot y_j-c_j\}
 =\max_j(u_j+\varepsilon G_j)
                   +\eta_\varepsilon\cdot y_m-\varepsilon G_m.
\]
The product of the Gumbel distribution functions shows that
$\max_j(u_j+\varepsilon G_j)$ has the law of
$\varepsilon G_m+\varepsilon\log\sum_j e^{u_j/\varepsilon}$.
Taking expectations gives \eqref{eq:atomic-noise-max}. The same
construction has unique maximizers because differences of distinct
independent Gumbels have continuous densities. Differentiation with
respect to $u_j$, justified by the bound $1$ on the difference
quotients, gives the Gibbs choice probability
$e^{u_j/\varepsilon}/\sum_k e^{u_k/\varepsilon}$.

For completeness, the distribution of the utility differences is
explicit. Since $e^{-G_m}$ is an exponential random variable of mean
one, conditioning on it gives
\begin{equation}\label{eq:atomic-Gumbel-differences}
 \mathbb P\bigl(\varepsilon(G_j-G_m)\le d_j, j<m\bigr)
 =\int_0^\infty
     e^{-v(1+\sum_{j<m}e^{-d_j/\varepsilon})}\,dv
 =\frac1{1+\sum_{j<m}e^{-d_j/\varepsilon}}.
\end{equation}
Its density is
\[
 \frac{(m-1)!}{\varepsilon^{m-1}}
 \frac{\exp(-\sum_{j<m}d_j/\varepsilon)}
      {(1+\sum_{j<m}e^{-d_j/\varepsilon})^m},
\]
which is smooth and positive everywhere. The invertible linear map
from these differences to $E$ proves the asserted density there.
All moments follow from the Gumbel tails.

Conversely, suppose an integrable centered noise satisfies
\eqref{eq:atomic-noise-max}. Set $a=0$, $c_m=0$ and
$D_j=\eta_\varepsilon\cdot(y_j-y_m)$. The one-sided derivatives
of the expected maximum with respect to $c_m$ are the negatives
of the probabilities that index $m$ is a strict or a weak maximizer.
Bounded difference quotients justify this assertion even if the noise
has atoms. The right-hand side of \eqref{eq:atomic-noise-max} is
differentiable, so these probabilities coincide. Differentiating
therefore gives, for every $d\in\mathbb R^{m-1}$,
\[
 \mathbb P(D_j\le d_j,\ j<m)
       =\frac1{1+\sum_{j<m}e^{-d_j/\varepsilon}}.
\]
This distribution has the positive density just computed. But
$D=B^{\mathsf T}\eta_\varepsilon$ belongs to
$\operatorname{range}B^{\mathsf T}$. Consequently $B$ must have
rank $m-1$, proving affine independence. When $B$ has that rank,
$B^{\mathsf T}$ is invertible on $E$, so the same distribution
also determines the projected noise law uniquely.

It remains to enforce the prescribed target masses. Consider
\[
 J(c)=\mathbb E\,\varepsilon
         \log\sum_j e^{(A\cdot y_j-c_j)/\varepsilon}
                   +\sum_jr_jc_j.
\]
This is finite for integrable $A$, is unchanged by adding a constant
to every $c_j$, and is strictly convex modulo constants. Indeed its
second derivative in a nonconstant direction is a strictly positive
Gibbs variance, bounded by a constant depending only on that direction
and $\varepsilon$, so differentiation under the expectation is valid.
In the gauge $\min_jc_j=0$, with $R=\max_j|y_j|$,
\[
 J(c)\ge -R\mathbb E|A|+(\min_jr_j)\max_jc_j.
\]
Hence $J$ has a unique minimizer modulo constants. Its gradient
equations are exactly $\mathbb E R_j=r_j$. The displayed Gibbs kernel
attains the entropy supremum: for every competing kernel $Q$ with
the same target masses, the difference between its objective and
the Gibbs objective is $-\varepsilon\mathbb E D(Q\|R)$.
The optimal value is therefore $\min_c J(c)-\varepsilon H(\nu)$.

By \eqref{eq:atomic-noise-max}, $J(c)$ is also
\[
 \mathbb E\max_j\{(A+\eta_\varepsilon)\cdot y_j-c_j\}
                       +\sum_jr_jc_j.
\]
For every coupling to $\nu$ this expression bounds its covariance
from above. At the minimizing $c$, the allocation
\eqref{eq:atomic-simplex-allocation} has the required masses and
attains that bound. It is thus covariance-optimal, which proves
\eqref{eq:atomic-simplex-functional} and the full allocation claim.
\end{proof}

\begin{corollary}[Equality of Bass calibrations and all proximal steps]
\label{cor:atomic-simplex-flow}
Let the target be supported on affinely independent points, let
$X\in L^2$ and let $\Xi\in L^1$ have any joint law. On
$L^2(\sigma(X))$, the entropy-regularized lifted Bass functional and
the unregularized functional with the state-dependent reference
$\mathcal L(\Xi+\eta_\varepsilon\mid X)$ satisfy
\begin{equation}\label{eq:atomic-simplex-Bass}
 V_{\Xi,\varepsilon}(Z)
      =V_{\Xi+\eta_\varepsilon,0}(Z)-\varepsilon H(\nu).
\end{equation}
Their minimizers, subgradients, exact variational flows and proximal
maps at every positive step size coincide. Projecting the hard
allocation onto the original $(X,\Xi)$ source gives its complete
entropy-optimal conditional law and therefore the same calibration
residual at every latent variable.

For two target points $y_-,y_+$, put $v=y_+-y_-$. The required noise
is
\[
 \eta_\varepsilon=\frac{v}{|v|^2}\,\ell_\varepsilon,
 \qquad
 \mathbb P(\ell_\varepsilon\le u)=\frac1{1+e^{-u/\varepsilon}}.
\]
In particular, for $\nu=r\delta_1+(1-r)\delta_{-1}$ with any
$0<r<1$, the scalar noise has logistic scale $\varepsilon/2$.
No symmetry or independence assumption on $(X,\Xi)$ is required.
\end{corollary}

\begin{proof}
Apply \eqref{eq:atomic-simplex-functional} to $A=Z+\Xi$ and subtract
$\mathbb E[Z\cdot X]$. All terms are finite because $X,Z\in L^2$,
$\Xi\in L^1$ and the target is finite. Equality up to a constant
gives the subgradient and proximal identities, and hence equality
of the corresponding variational flows. The full allocation claim
follows from \eqref{eq:atomic-simplex-allocation}. For $m=2$, the
Gumbel difference in \eqref{eq:atomic-Gumbel-differences} is logistic
of scale $\varepsilon$, which gives the displayed physical noise.
\end{proof}

The converse in Theorem~\ref{thm:atomic-simplex-noise} concerns one
additive noise law representing every offset vector $c$ before the
target multiplier is optimized. This precise requirement retains
the entire conditional choice kernel. The theorem makes no claim
about representations that are allowed to depend on a single
optimized source or a single target prior.

\section{Boundary calibration is governed by the reference tail}
\label{sec:atomic-boundary}
The preceding finite-time result permits every finite convex-order pair.
For non-atomic references, the boundary of convex order has a different
geometry. The following calculation identifies the complete scalar
mechanism and measures the terminal coupling as well as the latent variable.

\begin{theorem}[Tail formula and exact hitting criterion]
\label{thm:atomic-tail}
Let $\mu=\nu=\tfrac12(\delta_{-1}+\delta_1)$, let $X\sim\mu$, and let
$\Xi$ be independent of $X$, symmetric, and integrable. Write
\[
 S(u)=\mathbb P(\Xi>u),\qquad b=\operatorname*{ess\,sup}\Xi\in[0,\infty].
\]
At the centered latent variable $Z=zX$, the Bass functional is
\begin{equation}\label{eq:atomic-tail-energy}
 V_q(z)=\mathbb E|z+\Xi|-z
       =2\mathbb E(\Xi-z)_+
       =2\int_z^\infty S(u)\,du.
\end{equation}
Its infimum is zero. A finite minimizer exists exactly when $b<\infty$,
and then its minimizer set is $[b,\infty)$.

For $z_0<b$, the subgradient flow is increasing until calibration and
satisfies, almost everywhere before its hitting time,
\begin{equation}\label{eq:atomic-tail-flow}
 \dot z_t=2S(z_t),\qquad
 t=\frac12\int_{z_0}^{z_t}\frac{du}{S(u)}.
\end{equation}
If $b<\infty$, it reaches $b$ in finite time exactly when
\begin{equation}\label{eq:atomic-tail-hitting}
 T=\frac12\int_{z_0}^b\frac{du}{S(u)}<\infty.
\end{equation}
If this integral diverges, the flow approaches $b$ asymptotically.
For $b=\infty$, it escapes to $+\infty$ and $V_q(z_t)\to0$.

For every $z$, choose the covariance-optimal terminal variable
\[
 Y_z=\operatorname{sign}(zX+\Xi)\quad\text{when }zX+\Xi\ne0,
 \qquad Y_z=X\quad\text{when }zX+\Xi=0.
\]
It has law $\nu$ and realizes the least-norm calibration residual. The
unique martingale coupling of $\mu$ and $\nu$ is $Y=X$, and
\begin{align}
 \|\mathbb E[Y_z\mid X]-X\|_2&=2S(z),\label{eq:atomic-tail-residual}\\
 \mathbb E|Y_z-X|^2
 &=\int W_2^2(\mathcal L(Y_z\mid X=x),\delta_x)\,\mu(dx)
 =4S(z).\label{eq:atomic-tail-kernel}
\end{align}
\end{theorem}

\begin{proof}
The law of $zX+\Xi$ is symmetric. A coupling to the symmetric two-point
target has covariance at most $\mathbb E|zX+\Xi|$, and the stated
choice of $Y_z$ attains this bound. Simultaneously changing the signs
of $(X,\Xi)$ changes the sign of $Y_z$, including at ties, so $Y_z$
has the required terminal law. Symmetry and $\mathbb E\Xi=0$ give
\[
 \mathbb E|z+\Xi|-z
 =\mathbb E|z-\Xi|-\mathbb E(z-\Xi)
 =2\mathbb E(\Xi-z)_+.
\]
The tail integral formula follows by Tonelli's theorem. Dominated
convergence shows that this expression tends to zero as $z\to\infty$;
it vanishes exactly when $\Xi\le z$ almost surely. This proves the
attainment assertion.

The left and right derivatives of the convex energy are
$-2\mathbb P(\Xi\ge z)$ and $-2\mathbb P(\Xi>z)$. Its least-norm
subgradient is therefore $-2S(z)$. The maximal-monotone subgradient
flow uses this selection almost everywhere. On every compact interval
strictly below $b$, $S$ is bounded below by a positive constant.
Separating variables gives the second identity in
\eqref{eq:atomic-tail-flow}, first away from its countably many jumps
and then by absolute continuity. The inverse of this strictly
increasing time integral is the unique flow. It either reaches $b$
in the time \eqref{eq:atomic-tail-hitting} and then remains stationary,
or approaches its upper endpoint asymptotically. If $b=\infty$, no
finite limit is possible because $S$ is positive at every finite point.

Conditioning on $X=1$, the event $Y_z\ne X$ is $\{\Xi<-z\}$, whose
probability is $S(z)$ by symmetry. Conditioning on $X=-1$ gives the
same probability. Hence
$\mathbb E[Y_z\mid X]=(1-2S(z))X$, proving
\eqref{eq:atomic-tail-residual} and \eqref{eq:atomic-tail-kernel}.
Finally any martingale coupling of the two equal endpoint laws obeys
$\mathbb E|Y-X|^2=\mathbb E Y^2-\mathbb E X^2=0$, so it is the identity
coupling. The conditional Wasserstein identity follows because the
second measure in each conditional comparison is a point mass.
\end{proof}

\begin{corollary}[Gaussian and regularly varying references]
\label{cor:atomic-tail-rates}
Under Theorem~\ref{thm:atomic-tail}, the following asymptotics hold as
$t\to\infty$, independently of the finite starting point.

For $\Xi=\sigma G$, where $G$ is standard Gaussian and $\sigma>0$,
\begin{align}
 t&\sim\sigma\sqrt{\pi/2}\,
       \exp\bigl(z_t^2/(2\sigma^2)\bigr),
 &z_t&\sim\sigma\sqrt{2\log t},\label{eq:atomic-Gaussian-escape}\\
 V_q(z_t)&\sim\frac{\sigma^2}{2t\log t},
 &\|\mathbb E[Y_{z_t}\mid X]-X\|_2
       &\sim\frac{\sigma}{t\sqrt{2\log t}},\label{eq:atomic-Gaussian-energy}\\
 \mathbb E|Y_{z_t}-X|^2
       &\sim\frac{\sqrt2\,\sigma}{t\sqrt{\log t}}.
 \label{eq:atomic-Gaussian-kernel}
\end{align}
In particular,
$\|Y_{z_t}-X\|_2\sim2^{1/4}\sqrt\sigma\,
 t^{-1/2}(\log t)^{-1/4}$.

If $S(u)\sim c u^{-r}$ for some $c>0$ and $r>1$, then
\begin{align}
 z_t&\sim[2c(r+1)t]^{1/(r+1)},\label{eq:atomic-Pareto-escape}\\
 V_q(z_t)&\sim\frac{2c}{r-1}z_t^{1-r},&
 \|\mathbb E[Y_{z_t}\mid X]-X\|_2&\sim2c z_t^{-r},&
 \mathbb E|Y_{z_t}-X|^2&\sim4c z_t^{-r}.
 \label{eq:atomic-Pareto-errors}
\end{align}
These references are allowed throughout the integrable-source statement;
the condition $r>2$ also gives a finite second moment.
\end{corollary}

\begin{proof}
For the Gaussian case put $u=z/\sigma$, and let $\phi$ and
$\overline\Phi$ denote the standard Gaussian density and upper tail.
The elementary Gaussian tail expansions are
\[
 \overline\Phi(u)=\frac{\phi(u)}u
   \bigl(1-u^{-2}+O(u^{-4})\bigr),\qquad
 \phi(u)-u\overline\Phi(u)\sim\frac{\phi(u)}{u^2}.
\]
They follow by two integrations by parts of the Gaussian density.
Equation~\eqref{eq:atomic-tail-flow} gives
\[
 t=\frac\sigma2\int_{z_0/\sigma}^{z_t/\sigma}
                  \frac{dv}{\overline\Phi(v)}
 \sim\sigma\sqrt{\pi/2}\,e^{z_t^2/(2\sigma^2)}.
\]
For example, the last equivalence follows by differentiating the
numerator and denominator and using the first tail expansion.
It also gives $\phi(z_t/\sigma)\sim\sigma/(2t)$.
Now
$V_q(z)=2\sigma[\phi(u)-u\overline\Phi(u)]$, while the residual
and squared conditional error are $2\overline\Phi(u)$ and
$4\overline\Phi(u)$. Substitution proves all the Gaussian formulas.

For the power tail, comparison with $(1\pm\eta)c u^{-r}$ for large
$u$, followed by $\eta\downarrow0$, gives
\[
 \int^{z}\frac{du}{S(u)}\sim\frac{z^{r+1}}{c(r+1)},
 \qquad \int_z^\infty S(u)\,du\sim\frac{c}{r-1}z^{1-r}.
\]
Apply Theorem~\ref{thm:atomic-tail} and invert the first relation.
\end{proof}

\begin{corollary}[Bounded references and discontinuous terminal recovery]
\label{cor:atomic-bounded-tail}
If $S(u)\sim c(b-u)^a$ as $u\uparrow b<\infty$, with $c>0$ and
$a\ge0$, finite hitting occurs exactly when $a<1$.
For a uniform reference on $[-b,b]$, where $b>0$ and $-b\le z_0<b$,
\[
 b-z_t=(b-z_0)e^{-t/b},\qquad
 V_q(z_t)=\frac{(b-z_t)^2}{2b},\qquad
 \mathbb E|Y_{z_t}-X|^2=\frac{2(b-z_t)}b.
\]
For $q=\tfrac12(\delta_{-b}+\delta_b)$ and $0\le z_0<b$,
\[
 z_t=\min\{z_0+t,b\},\qquad T=b-z_0.
\]
In the latter example $V_q(z_t)=b-z_t$ before hitting. The squared
conditional error is exactly $2$ for every $t<T$, and is zero for
$t\ge T$ with the tie allocation in Theorem~\ref{thm:atomic-tail}.
Already for this one fixed reference, no modulus tending to zero
bounds the conditional terminal error in terms of either the latent
distance to the minimizer set or the energy gap.
\end{corollary}
\begin{proof}
The power comparison makes \eqref{eq:atomic-tail-hitting} finite
exactly for $a<1$. For the uniform law,
$S(z)=(b-z)/(2b)$ on $[-b,b]$, so direct integration of the flow
and tail energy proves the displayed identities. For the two-point
law, $S(z)=1/2$ on $[0,b)$ and $S(z)=0$ on $[b,\infty)$.
The velocity is therefore one before hitting and zero afterwards.
Equations~\eqref{eq:atomic-tail-energy} and
\eqref{eq:atomic-tail-kernel} give the energy and the jump in terminal
error. As $z\uparrow b$, both $V_q(z)=b-z$ and the distance to
$[b,\infty)$ vanish, while the squared conditional error remains $2$.
\end{proof}

\begin{remark}[An arbitrarily small smoothing can remove attainment]
\label{rem:atomic-smoothing}
At this boundary pair, the deterministic reference $q_0=\delta_0$
gives $V_0(z)=|z|-z$ and minimizer half-line $[0,\infty)$.
For every $\sigma>0$, the Gaussian reference $N(0,\sigma^2)$ gives
no finite minimizer and the exact escape rates above. Thus
$q_\sigma\to q_0$ in every finite Wasserstein metric while finite
attainment is lost. This comparison pinpoints the boundary obstruction
to extending finite-reference attainment by smoothing the reference.
\end{remark}

\begin{proposition}[Entropy regularization as logistic convolution]
\label{prop:atomic-logistic}
Keep the binary symmetric endpoint pair and the independent symmetric
integrable reference $\Xi$ of Theorem~\ref{thm:atomic-tail}. At temperature
$\varepsilon>0$, let $L_\varepsilon$ be independent logistic noise with
\[
 \mathbb P(L_\varepsilon>u)=\frac1{1+e^{2u/\varepsilon}}.
\]
Then the entropy-regularized Bass functional satisfies the exact identity
\begin{equation}\label{eq:atomic-logistic-energy}
 V_{q,\varepsilon}(z)+\varepsilon\log2
 =\mathbb E|z+\Xi+L_\varepsilon|-z
 =V_{q*\mathcal L(L_\varepsilon)}(z).
\end{equation}
The Gibbs allocation itself is realized by
\begin{equation}\label{eq:atomic-logistic-allocation}
 Y_z=\operatorname{sign}(zX+\Xi+L_\varepsilon).
\end{equation}
Thus the entire entropic flow, its calibration residual and its
conditional terminal error obey Theorem~\ref{thm:atomic-tail} with
the convolved reference. In particular, the regularized infimum is
$-\varepsilon\log2$, and it has no finite minimizer.

If $C_\varepsilon=\mathbb E e^{2\Xi/\varepsilon}<\infty$, then
\begin{align}
 z_t&=\frac{\varepsilon}{2}
          \log\frac{4C_\varepsilon t}{\varepsilon}+o(1),
 \label{eq:atomic-logistic-escape}\\
 V_{q,\varepsilon}(z_t)+\varepsilon\log2
      &\sim\frac{\varepsilon^2}{4t},&
 \|\mathbb E[Y_{z_t}\mid X]-X\|_2
      &\sim\frac{\varepsilon}{2t},&
 \mathbb E|Y_{z_t}-X|^2&\sim\frac{\varepsilon}{t}.
 \label{eq:atomic-logistic-rates}
\end{align}
For a Gaussian reference of variance $\sigma^2$,
\[
 z_t=\frac{\sigma^2}{\varepsilon}
       +\frac{\varepsilon}{2}\log\frac{4t}{\varepsilon}+o(1).
\]
If instead $\mathbb P(\Xi>u)\sim c u^{-r}$ with $r>1$, the logistic
convolution has the same tail asymptotic, so all power-tail formulas
in Corollary~\ref{cor:atomic-tail-rates} remain valid.
\end{proposition}

\begin{proof}
For the two-point target, symmetry of $zX+\Xi$ makes the zero target
multiplier satisfy both marginal equations. Gibbs duality therefore
gives
\[
 F_{q,\varepsilon}(z)
       =\varepsilon\mathbb E\log\cosh((z+\Xi)/\varepsilon).
\]
This is finite because $\Xi$ is integrable. Its conditional Gibbs
probabilities are realized by adding $L_\varepsilon$ and taking the
sign, since
\[
 \mathbb P(a+L_\varepsilon>0)
       =\frac{1+\tanh(a/\varepsilon)}2.
\]
The allocation in \eqref{eq:atomic-logistic-allocation} consequently
retains the full $(X,\Xi)$ source and the prescribed terminal marginal.

For every real $a$,
\[
 \mathbb E|a+L_\varepsilon|
       =\varepsilon\log(2\cosh(a/\varepsilon)).
\]
Indeed, the derivatives of the two sides are $\tanh(a/\varepsilon)$,
and at $a=0$ both equal $\varepsilon\log2$, as follows by integrating
the logistic tail. Averaging this identity proves
\eqref{eq:atomic-logistic-energy}. The convolved reference is symmetric,
integrable and unbounded on both sides, so the attainment and exact
flow conclusions follow from Theorem~\ref{thm:atomic-tail}.

Put $a=2/\varepsilon$ and
$\widetilde S(z)=\mathbb P(\Xi+L_\varepsilon>z)$. Then
\[
 e^{az}\widetilde S(z)
   =\mathbb E\frac{e^{a\Xi}}{1+e^{-a(z-\Xi)}}
       \longrightarrow C_\varepsilon
\]
by dominated convergence whenever $C_\varepsilon<\infty$.
The exact time integral and the tail-energy formula give
\[
 t\sim\frac{e^{az_t}}{2aC_\varepsilon},\qquad
 V_{q,\varepsilon}(z_t)+\varepsilon\log2
       \sim\frac{2C_\varepsilon}{a}e^{-az_t}.
\]
Together with the residual and conditional-error identities, these
prove \eqref{eq:atomic-logistic-escape}--\eqref{eq:atomic-logistic-rates}.
For a Gaussian reference,
$C_\varepsilon=e^{2\sigma^2/\varepsilon^2}$, giving the displayed shift.

Finally, for $0<\eta<1$,
\[
 \mathbb P(\Xi>(1+\eta)z)-\mathbb P(L_\varepsilon<-\eta z)
 \le\widetilde S(z)
 \le\mathbb P(\Xi>(1-\eta)z)+\mathbb P(L_\varepsilon>\eta z).
\]
The logistic tails are exponentially small. Divide by $c z^{-r}$,
let $z\to\infty$, and then let $\eta\downarrow0$. This proves
$\widetilde S(z)\sim c z^{-r}$ and the power-tail assertion.
\end{proof}

For the Gaussian reference, the unregularized latent escape has order
$\sqrt{\log t}$, whereas every fixed positive entropy temperature
gives the logarithmic law
\eqref{eq:atomic-logistic-escape}. The exact convolution identity
specifies the complete conditional allocation through this change of
long-time regime.

\end{document}